\documentclass[11pt,reqno]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage[margin=1.1in]{geometry}
\usepackage{booktabs}
\usepackage{array}
\usepackage[colorlinks=true,citecolor=blue,linkcolor=blue,urlcolor=blue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\title{Explicit bounds for odd perfect and quasiperfect numbers}
\author{Frank Vega}
\address{Information Physics Institute, 840 W 67th St, Hialeah, FL 33012, USA}
\email{vega.frank@gmail.com}

\begin{document}

\begin{abstract}
Let $N$ be an odd perfect number or a quasiperfect number, and let $B(N) = \prod_{p \mid N} (1+1/p)$. We prove that $2 < N/\varphi(N) < 2.17372$ and that $105 \nmid N$, and we obtain explicit two-sided bounds for $B(N)$ according to the value of $\gcd(15,N)$. For an odd perfect number $N$, they give $B(N) > 1.90281$, $1.70584$, $1.83233$ and $1.67856$ when $\gcd(15,N) = 1$, $3$, $5$ and $15$, respectively, and $B(N) < 1.84348$, $1.93549$ and $1.84125$ when $\gcd(15,N) = 3$, $5$ and $15$. We also bound the abundancy indices of $N \operatorname{rad}(N)$ and $N/\operatorname{rad}(N)$ and the functions $\sigma^{\pm}$, $\varphi^{+}$ and $\psi^{+}$ of S\'andor and Atanassov at $N$, and we bound the number $k$ of distinct prime factors of $N$ from below in terms of its least prime factor. If $p_{1} < \cdots < p_{k}$ are the prime factors of $N$ and $m_{i}$ is the part of $N$ composed of $p_{1}, \dots, p_{i-1}$, then $p_{i} < 2 + 2(k-i+1) I(m_{i})^{2}/(4 - I(m_{i})^{2})$, where $I(n) = \sigma(n)/n$; in particular $p_{1} < 2k/3 + 2$. For a quasiperfect number $N$ we prove that $\sum_{p \mid N} 1/p < \log I(N)$, that $p^{4} \mid N$ for every prime factor $p \equiv 3 \pmod{8}$ and $p^{6} \mid N$ for every prime factor $p \equiv 5 \pmod{8}$, that $\operatorname{rad}(N) \leq N^{1/2}$, with $\operatorname{rad}(N) \leq N^{1/2}/3$ if $3 \mid N$, and that two quasiperfect numbers differ by more than $4 \cdot 10^{35/2}$. Assuming the $ABC$ conjecture, $\operatorname{rad}(\sigma(N)) \geq c_{\varepsilon} N^{1/2-\varepsilon}$, only finitely many pairs of an even perfect number and a quasiperfect number lie at a given distance, and no three perfect or quasiperfect numbers lie in an interval of fixed length infinitely often. Finally, for the shifted abundancy indices $I^{+}(n) = 1 + \sum_{d \mid n, \, d > 1} 1/(d+1)$ and $I^{-}(n) = 1 + \sum_{d \mid n, \, d > 1} 1/(d-1)$, we determine the optimal constants in the comparisons of $I^{+}$, $I$ and $I^{-}$ on the odd integers and on the odd integers with at most one odd exponent, and we deduce $1.8471 < I^{+}(N) < 2 < I^{-}(N) < 2.2722$ and $I^{-}(N) - I^{+}(N) < 0.42493$ for every odd perfect or quasiperfect number $N$.
\end{abstract}

\maketitle

\section{Introduction}

A positive integer $n$ is called \emph{perfect} if it equals the sum of its proper positive divisors. Equivalently, $\sigma(n) = 2n$, where $\sigma(n)$ is the sum-of-divisors function. The first examples are $6 = 1+2+3$ and $28 = 1+2+4+7+14$. Euclid proved that, if $2^{p}-1$ is prime, then $2^{p-1}(2^{p}-1)$ is a perfect number, and Euler proved that every even perfect number has this form~\cite{Dick19}. Whether an odd perfect number exists is an open problem. Many necessary conditions are known; for example, an odd perfect number has at least ten distinct prime divisors~\cite{Nil15} and exceeds $10^{1500}$~\cite{Och12}.

A positive integer $N$ is called \emph{quasiperfect} if $\sigma(N) = 2N+1$. No quasiperfect number is known, and whether one exists is also an open problem. A quasiperfect number is an odd square greater than $10^{35}$ with at least seven distinct prime divisors~\cite{hagis1982some}.

This paper studies, for such numbers, the multiplicative quantity
\begin{equation}\label{eq:Bdef}
B(n) \; = \; \prod_{p \mid n} \Bigl( 1 + \frac{1}{p} \Bigr) ,
\end{equation}
together with the abundancy index $I(n) = \sigma(n)/n$ and the quotient $n/\varphi(n)$, where $\varphi$ is Euler's totient function. Section~\ref{sec:background} records notation and known facts. Section~\ref{sec:main} proves two lower bounds for $B(n)$ in terms of $n/\varphi(n)$ and one upper bound for $B(n)$ in terms of $I(n)$, valid for general integers $n$. Section~\ref{sec:totient} bounds $n/\varphi(n)$ from above when $n$ is odd and $2 \leq I(n) \leq 2 + 10^{-35}$. Section~\ref{sec:application} combines these results for odd perfect and quasiperfect numbers. Section~\ref{sec:rad} bounds the abundancy index of $N \operatorname{rad}(N)$. Section~\ref{sec:SA} treats the functions $\sigma^{+}$, $\sigma^{-}$, $\varphi^{+}$ and $\psi^{+}$ of S\'andor and Atanassov. Section~\ref{sec:least} relates the least prime factor of $N$ to the number of its distinct prime factors. Section~\ref{sec:primes} bounds each prime factor of $N$ in terms of the number of distinct prime factors and of the smaller prime factors. Section~\ref{sec:bound} bounds the sum of the reciprocals of the prime divisors of a quasiperfect number. Section~\ref{sec:radical} treats the exponents and the radical of a quasiperfect number and, assuming the $ABC$ conjecture, the distance between perfect and quasiperfect numbers. Sections~\ref{sh:sec:intro}--\ref{sh:sec:experiments} treat the shifted abundancy indices $I^{+}$ and $I^{-}$.

The values of $I$ have been studied by Laatsch~\cite{laatsch1986}, Weiner~\cite{weiner2000}, Ryan~\cite{ryan2003}, Holdener~\cite{holdener2006}, and Stanton and Holdener~\cite{holdenerstanton2007}; see also~\cite{hardywright2008}. The abundancy indices of the divisors of an odd perfect number have been studied by Dris~\cite{dris2012} and by Chen and Chen~\cite{chenchen2014}. For odd perfect numbers, the statement $105 \nmid N$ is due to K\"uhnel~\cite{Kuhnel50}, and upper bounds for $N/\varphi(N)$ and two-sided bounds for $\sum_{p \mid N} 1/p$ according to the value of $\gcd(15,N)$ are quoted in~\cite{Zelinsky25}. Accordingly, for odd perfect numbers, part (b) of Theorem~\ref{thm:main} is K\"uhnel's theorem, and the upper bound in part (a) is weaker than the bounds for $N/\varphi(N)$ quoted in~\cite{Zelinsky25}, the largest of which is $2.165439$; these two statements are proved here by one argument that also covers quasiperfect numbers.

\section{Background}\label{sec:background}

Throughout, $p$ denotes a prime, and $\nu_{p}(n)$ denotes the largest nonnegative integer $a$ such that $p^{a} \mid n$.

\begin{proposition}\label{prop:sigma-formula}
Let $n > 1$. Then $\sigma(n) = \prod_{p \mid n} \left(1 + p + \cdots + p^{\nu_p(n)}\right)$~\cite{Lag02}.
\end{proposition}

\begin{definition}\label{def:abundancy-index}
The \emph{abundancy index} of a positive integer $n$ is $I(n) := \sigma(n)/n$.
\end{definition}

\begin{proposition}\label{prop:abundancy-bound}
Let $n = \prod_{i=1}^{k} p_i^{a_i}$, where $p_1,\dots,p_k$ are distinct primes and $a_1,\dots,a_k$ are positive integers. Then
\begin{equation}\label{eq:abundancy-triple-identity}
I(n) \; = \; \prod_{i=1}^{k} \left(1 + \frac{1}{p_i} + \cdots + \frac{1}{p_i^{a_i}}\right)
\; = \; \left(\prod_{i=1}^{k} \frac{p_i}{p_i-1}\right) \left(\prod_{i=1}^{k} \left(1 - \frac{1}{p_i^{a_i+1}}\right)\right) .
\end{equation}
In particular, $I(n) < \prod_{i=1}^{k} \dfrac{p_i}{p_i-1} = \dfrac{n}{\varphi(n)}$~\cite{dimitrov2024inequalities,Her18}.
\end{proposition}

\begin{proof}
The identities follow from Proposition~\ref{prop:sigma-formula} after dividing by $n$ and evaluating the finite geometric sums. The strict inequality follows because $0 < 1 - p_i^{-(a_i+1)} < 1$ for every $i$, and the final identity is the product formula for $n/\varphi(n)$.
\end{proof}

We write
\begin{equation}\label{eq:Phidef}
\Phi(n) \; = \; \frac{n}{\varphi(n)} \; = \; \prod_{p \mid n} \frac{p}{p-1} , \qquad
A(n) \; = \; \prod_{p \mid n} \Bigl( 1 - \frac{1}{p^{\nu_{p}(n)+1}} \Bigr) , \qquad
C(n) \; = \; \prod_{p \mid n} \frac{p^{2}}{p^{2}-1} .
\end{equation}

\begin{lemma}\label{lem:identities}
For every integer $n > 1$,
\begin{equation}\label{eq:IAP}
I(n) \; = \; A(n) \, \Phi(n) , \qquad \Phi(n) \; = \; B(n) \, C(n) , \qquad I(n) \; = \; A(n) \, B(n) \, C(n) ,
\end{equation}
and $0 < A(n) < 1 < C(n)$.
\end{lemma}

\begin{proof}
The first identity is \eqref{eq:abundancy-triple-identity}. The second follows from $\dfrac{p}{p-1} = \dfrac{p+1}{p} \cdot \dfrac{p^{2}}{p^{2}-1}$ for every prime $p$, and the third from the first two. Every factor of $A(n)$ lies strictly between $0$ and $1$, and every factor of $C(n)$ exceeds $1$.
\end{proof}

\begin{proposition}\label{prop:perfect}
A positive integer $n$ is perfect if and only if $I(n) = 2$, and quasiperfect if and only if $I(n) = 2 + 1/n$.
\end{proposition}

\begin{proposition}\label{prop:odd-perfect-min-factors}
If $N$ is an odd perfect number, then $N = q^{e} s^{2}$ with $q$ prime, $q \equiv e \equiv 1 \pmod{4}$ and $\gcd(q,s) = 1$~\cite{Dick19}, and $N$ has at least ten distinct prime divisors~\cite{Nil15}.
\end{proposition}

\begin{proposition}\label{prop:quasiperfect-lowerbound}
If $N$ is a quasiperfect number, then $N$ is an odd square greater than $10^{35}$ and has at least seven distinct prime divisors~\cite{hagis1982some}.
\end{proposition}

\begin{proposition}\label{prop:quasiperfect-facts}
Let $N$ be a quasiperfect number. Then every prime factor of $\sigma(N)$ is congruent to $1$ or $3$ modulo $8$, and $\sigma(m) < 2m$ for every proper divisor $m$ of $N$~\cite{hagis1982some}.
\end{proposition}

\begin{proposition}\label{prop:zeta}
We have $\prod_{p} (1 - p^{-2})^{-1} = \zeta(2) = \pi^{2}/6$, $\prod_{p} (1 - p^{-3})^{-1} = \zeta(3)$, $\prod_{p} (1 - p^{-4})^{-1} = \zeta(4) = \pi^{4}/90$ and $\prod_{p} (1 - p^{-6})^{-1} = \zeta(6) = \pi^{6}/945$, the products being taken over all primes~\cite{Apostol76}.
\end{proposition}

\section{Bounds for $B(n)$}\label{sec:main}

\subsection{A lower bound with an exponent}

\begin{lemma}\label{lem:rdecreasing}
For every real $x > 1$, the quantity
\begin{equation}
r(x) \; = \; \frac{\log \bigl( x/(x-1) \bigr)}{\log \bigl( (x+1)/x \bigr)}
\end{equation}
is well defined, exceeds $1$, and is strictly decreasing.
\end{lemma}

\begin{proof}
Both $\log\bigl(x/(x-1)\bigr)$ and $\log\bigl((x+1)/x\bigr)$ are positive for $x>1$, and the first exceeds the second because $x/(x-1) > (x+1)/x$ is equivalent to $x^{2} > x^{2}-1$; this gives $r(x) > 1$. For monotonicity, write $\psi(t) = t \log t$, so that $\psi''(t) = 1/t > 0$ on $(0,\infty)$ and $\psi$ is strictly convex there. Strict convexity gives $\psi(x-1) + \psi(x+1) > 2\psi(x)$, that is,
\begin{equation}\label{eq:convstep}
(x+1)\log \frac{x+1}{x} \; > \; (x-1) \log \frac{x}{x-1} .
\end{equation}
Put $u(x) = \log\bigl(x/(x-1)\bigr)$ and $v(x) = \log\bigl((x+1)/x\bigr)$, so that $r = u/v$, $u'(x) = -1/\bigl(x(x-1)\bigr)$ and $v'(x) = -1/\bigl(x(x+1)\bigr)$. Then
\begin{equation}
u'(x)v(x) - u(x)v'(x) \; = \; \frac{(x-1)u(x) - (x+1)v(x)}{x(x-1)(x+1)} ,
\end{equation}
which is negative by \eqref{eq:convstep}. Since $r' = (u'v - uv')/v^{2}$, we obtain $r'(x) < 0$.
\end{proof}

\begin{lemma}\label{prop:ppa-exact}
For every prime $p$, $\Bigl( 1 + \dfrac{1}{p} \Bigr)^{r(p)} = \dfrac{p}{p-1}$.
\end{lemma}

\begin{proof}
By the definition of $r(p)$, $\bigl( 1 + 1/p \bigr)^{r(p)} = \exp \bigl( r(p) \log \tfrac{p+1}{p} \bigr) = \exp \bigl( \log \tfrac{p}{p-1} \bigr) = \tfrac{p}{p-1}$.
\end{proof}

\begin{theorem}\label{thm:Blower}
Let $n$ be an integer with at least two distinct prime factors, let $p_{0}$ be the least prime factor of $n$, and let $r$ be the function of Lemma~\ref{lem:rdecreasing}, so that $r(p_{0}) = \log\bigl(p_{0}/(p_{0}-1)\bigr)/\log\bigl((p_{0}+1)/p_{0}\bigr)$. Then
\begin{equation}\label{eq:Blower-sharp}
B(n) \; > \; \Phi(n)^{1/r(p_{0})} .
\end{equation}
If $n = p^{a}$ is a prime power, then $B(n) = \Phi(n)^{1/r(p)}$.
\end{theorem}

\begin{proof}
Write $n = \prod_{i=1}^{k} p_{i}^{a_{i}}$ with $p_{0} = p_{1} < \cdots < p_{k}$ and $k \geq 2$. By \eqref{eq:Phidef} and Lemma~\ref{prop:ppa-exact}, $\Phi(n) = \prod_{i=1}^{k} \bigl(1+1/p_{i}\bigr)^{r(p_{i})}$. Lemma~\ref{lem:rdecreasing} gives $r(p_{i}) \leq r(p_{0})$, with equality if and only if $i = 1$; since $1 + 1/p_{i} > 1$, it follows that $\bigl(1+1/p_{i}\bigr)^{r(p_{i})} \leq \bigl(1+1/p_{i}\bigr)^{r(p_{0})}$, with strict inequality for $i = k$. Multiplying,
\begin{equation}
\Phi(n) \; = \; \prod_{i=1}^{k} \Bigl( 1 + \frac{1}{p_{i}} \Bigr)^{r(p_{i})} \; < \; \prod_{i=1}^{k} \Bigl( 1 + \frac{1}{p_{i}} \Bigr)^{r(p_{0})} \; = \; B(n)^{r(p_{0})} .
\end{equation}
Since $r(p_{0}) > 0$, taking $r(p_{0})$-th roots gives \eqref{eq:Blower-sharp}. For $n = p^{a}$, Lemma~\ref{prop:ppa-exact} gives $\Phi(n) = p/(p-1) = (1+1/p)^{r(p)} = B(n)^{r(p)}$.
\end{proof}

\begin{corollary}\label{cor:BopnBqpn}
Let $n$ be an odd integer with at least two distinct prime factors, and let $m = r(3) = \log(3/2)/\log(4/3)$. Then
\begin{equation}
B(n) \; > \; \Phi(n)^{1/m} \; > \; I(n)^{1/m} .
\end{equation}
In particular, if $I(n) \geq 2$, then $B(n) > 2^{1/m} = 1.635250087\ldots$.
\end{corollary}

\begin{proof}
The least prime factor $p_{0}$ of $n$ satisfies $p_{0} \geq 3$, so $r(p_{0}) \leq m$ by Lemma~\ref{lem:rdecreasing}. Since $\Phi(n) > 1$, Theorem~\ref{thm:Blower} gives $B(n) > \Phi(n)^{1/r(p_{0})} \geq \Phi(n)^{1/m}$, and $\Phi(n) > I(n)$ by Proposition~\ref{prop:abundancy-bound}.
\end{proof}

\subsection{A linear lower bound}

For a prime $p_{0}$, write
\begin{equation}\label{eq:Zdef}
Z(p_{0}) \; = \; \prod_{p \geq p_{0}} \frac{p^{2}}{p^{2}-1} \; = \; \zeta(2) \prod_{p < p_{0}} \Bigl( 1 - \frac{1}{p^{2}} \Bigr) ,
\end{equation}
the second equality holding by Proposition~\ref{prop:zeta}. Thus $Z(2) = \pi^{2}/6$, $Z(3) = \pi^{2}/8$ and $Z(5) = \pi^{2}/9$.

\begin{theorem}\label{thm:Blinear}
Let $n > 1$ be an integer with least prime factor $p_{0}$. Then $C(n) < Z(p_{0})$ and
\begin{equation}\label{eq:Blinear}
B(n) \; > \; \frac{\Phi(n)}{Z(p_{0})} .
\end{equation}
In particular, $B(n) > \dfrac{8}{\pi^{2}} \, \Phi(n)$ for every odd $n > 1$.
\end{theorem}

\begin{proof}
The prime divisors of $n$ form a finite subset of the primes $p \geq p_{0}$, and every factor $p^{2}/(p^{2}-1)$ exceeds $1$. Hence $C(n) < Z(p_{0})$, the inequality being strict because infinitely many factors are omitted. By Lemma~\ref{lem:identities}, $B(n) = \Phi(n)/C(n) > \Phi(n)/Z(p_{0})$. If $n$ is odd, then $p_{0} \geq 3$ and $Z(p_{0}) \leq Z(3) = \pi^{2}/8$.
\end{proof}

\begin{proposition}\label{prop:compare}
Let $m = r(3)$ and let $\Phi > 1$ be real. Then $\Phi^{1/m} > \dfrac{8}{\pi^{2}} \, \Phi$ if and only if
\begin{equation}
\Phi \; < \; \Bigl( \frac{\pi^{2}}{8} \Bigr)^{m/(m-1)} \; = \; 2.060569542\ldots .
\end{equation}
\end{proposition}

\begin{proof}
Since $m > 1$ by Lemma~\ref{lem:rdecreasing}, the inequality $\Phi^{1/m} > (8/\pi^{2}) \Phi$ is equivalent to $\Phi^{1 - 1/m} < \pi^{2}/8$, that is, to $\Phi < (\pi^{2}/8)^{m/(m-1)}$.
\end{proof}

\subsection{An upper bound}

\begin{lemma}\label{lem:Bupper}
For every integer $n > 1$,
\begin{equation}\label{eq:Bupper}
B(n) \; \leq \; I(n) \prod_{\substack{p \mid n \\ \nu_{p}(n) \geq 2}} \Bigl( 1 + \frac{1}{p(p+1)} \Bigr)^{-1} .
\end{equation}
\end{lemma}

\begin{proof}
For a prime $p$ and an integer $a \geq 1$ we have $I(p^{a}) \geq 1 + 1/p$. If $a \geq 2$, then
\begin{equation}
I(p^{a}) \; \geq \; 1 + \frac{1}{p} + \frac{1}{p^{2}} \; = \; \Bigl( 1 + \frac{1}{p} \Bigr) \Bigl( 1 + \frac{1}{p(p+1)} \Bigr) .
\end{equation}
Multiplying over the prime divisors of $n$ and using the multiplicativity of $I$ gives $I(n) \geq B(n) \prod_{p \mid n, \, \nu_{p}(n) \geq 2} \bigl( 1 + 1/(p(p+1)) \bigr)$.
\end{proof}

\subsection{Bounds in terms of the sum of the reciprocals of the prime divisors}

For a positive integer $n$ write $\Theta(n) = \sum_{p \mid n} 1/p$, and for a prime $p$ write
\begin{equation}\label{eq:edef}
\varepsilon(p) \; = \; \frac{1}{p} - \log\Bigl( 1 + \frac{1}{p} \Bigr) ,
\end{equation}
so that $\varepsilon(p) > 0$, because $\log(1+x) < x$ for $x > 0$. Let $\gamma$ denote Euler's constant and let
\begin{equation}\label{eq:Mertens}
M \; = \; \gamma + \sum_{p} \Bigl( \log\Bigl( 1 - \frac{1}{p} \Bigr) + \frac{1}{p} \Bigr) \; = \; 0.2614972128\ldots
\end{equation}
denote the Mertens constant~\cite{RS62}.

\begin{lemma}\label{lem:delta}
We have
\begin{equation}\label{eq:eps-all}
\sum_{p} \varepsilon(p) \; = \; \log \zeta(2) - \gamma + M \; = \; 0.1819818504\ldots ,
\end{equation}
the sum being taken over all primes, and
\begin{equation}\label{eq:delta}
\delta \; := \; \sum_{p \text{ odd prime}} \varepsilon(p) \; = \; \log \zeta(2) - \gamma + M - \frac{1}{2} + \log \frac{3}{2} \; = \; 0.0874469585\ldots .
\end{equation}
Consequently, for every odd integer $n > 1$,
\begin{equation}\label{eq:BT}
0 \; < \; \sum_{p \mid n} \varepsilon(p) \; < \; \delta \qquad \text{and} \qquad e^{\Theta(n) - \delta} \; < \; B(n) \; < \; e^{\Theta(n)} .
\end{equation}
\end{lemma}

\begin{proof}
For every prime $p$ we have $\log(1 + 1/p) = \log(1 - 1/p^{2}) - \log(1 - 1/p)$, hence
\begin{equation}
\varepsilon(p) \; = \; \Bigl( \frac{1}{p} + \log\Bigl( 1 - \frac{1}{p} \Bigr) \Bigr) - \log\Bigl( 1 - \frac{1}{p^{2}} \Bigr) .
\end{equation}
Both series $\sum_{p} \bigl( 1/p + \log(1 - 1/p) \bigr)$ and $\sum_{p} \log(1 - 1/p^{2})$ converge absolutely; the first equals $M - \gamma$ by \eqref{eq:Mertens} and the second equals $-\log \zeta(2)$ by Proposition~\ref{prop:zeta}. This gives \eqref{eq:eps-all}, and \eqref{eq:delta} follows on removing the term $\varepsilon(2) = \tfrac{1}{2} - \log\tfrac{3}{2}$. If $n > 1$ is odd, its prime divisors form a finite nonempty set of odd primes and every $\varepsilon(p)$ is positive, which gives the first part of \eqref{eq:BT}. Finally,
\begin{equation}\label{eq:logBT}
\log B(n) \; = \; \sum_{p \mid n} \log\Bigl( 1 + \frac{1}{p} \Bigr) \; = \; \Theta(n) - \sum_{p \mid n} \varepsilon(p) ,
\end{equation}
which gives the second part of \eqref{eq:BT}.
\end{proof}

\section{An upper bound for $n/\varphi(n)$}\label{sec:totient}

Write
\begin{equation}\label{eq:P3}
P_{3} \; = \; \prod_{p \text{ odd prime}} \Bigl( 1 - \frac{1}{p^{3}} \Bigr) \; = \; \frac{8}{7 \zeta(3)} \; = \; 0.950751282949\ldots ,
\end{equation}
the evaluation following from Proposition~\ref{prop:zeta} upon removing the factor $(1-2^{-3})^{-1} = 8/7$ at $p=2$. The numerical bounds of this section use only the inequality $\zeta(3) < 1.2020569032$, which gives $P_{3} > 0.9507512829$, $(2+10^{-35})/P_{3} < 2.1035995807$ and $31(2+10^{-35})/(30 P_{3}) < 2.1737195667$.

The constant $10^{-35}$ in the next lemma comes from Proposition~\ref{prop:quasiperfect-lowerbound}: a quasiperfect number $N$ satisfies $N > 10^{35}$, so that $I(N) = 2 + 1/N < 2 + 10^{-35}$.

\begin{lemma}\label{lem:Phibound}
Let $n$ be odd with $2 \leq I(n) \leq 2 + 10^{-35}$.
\begin{enumerate}
\item[(i)] If $\nu_{p}(n) \geq 2$ for every prime $p \mid n$, then $A(n) > P_{3}$ and $\Phi(n) < (2+10^{-35})/P_{3} < 2.10360$.
\item[(ii)] If $\nu_{q}(n) = 1$ for exactly one prime $q \mid n$, where $q \geq 5$, and $\nu_{p}(n) \geq 2$ for every other prime $p \mid n$, then
\begin{equation}
A(n) \; > \; \frac{30}{31} \, P_{3} \; = \; 0.920081886\ldots , \qquad \Phi(n) \; < \; 2.17372 .
\end{equation}
\end{enumerate}
In both cases $2 < \Phi(n) < 2.17372$.
\end{lemma}

\begin{proof}
In case (i), $1 - p^{-(\nu_{p}(n)+1)} \geq 1 - p^{-3}$ for every $p \mid n$, so
\begin{equation}
A(n) \; \geq \; \prod_{p \mid n} \bigl(1-p^{-3}\bigr) \; > \; \prod_{p \text{ odd prime}} \bigl(1-p^{-3}\bigr) \; = \; P_{3} ,
\end{equation}
the second inequality holding because the prime divisors of $n$ form a finite set of odd primes and every omitted factor lies strictly between $0$ and $1$. By \eqref{eq:IAP}, $\Phi(n) = I(n)/A(n) < (2+10^{-35})/P_{3} = 2.1035995\ldots < 2.10360$.

In case (ii), the factor of $A(n)$ at $q$ equals $1 - q^{-2}$, and the remaining prime divisors of $n$ form a finite set of odd primes different from $q$. As in case (i),
\begin{equation}
A(n) \; > \; \bigl(1-q^{-2}\bigr) \prod_{\substack{p \text{ odd prime} \\ p \neq q}} \bigl(1-p^{-3}\bigr) \; = \; \frac{1-q^{-2}}{1-q^{-3}} \, P_{3} \; = \; \Bigl( 1 - \frac{1}{q^{2}+q+1} \Bigr) P_{3} .
\end{equation}
The factor $1 - 1/(q^{2}+q+1)$ is increasing in $q$, so for $q \geq 5$ it is at least $30/31$. Hence $A(n) > \tfrac{30}{31} P_{3}$, and by \eqref{eq:IAP}, $\Phi(n) = I(n)/A(n) < 31 (2+10^{-35})/(30 P_{3}) = 2.1737195\ldots < 2.17372$.

Finally, in either case, $A(n) < 1$ and $I(n) \geq 2$ give $\Phi(n) = I(n)/A(n) > 2$.
\end{proof}

\begin{lemma}\label{lem:cases}
Let $N$ be an odd perfect number or a quasiperfect number. Then $N$ is odd, $2 \leq I(N) \leq 2 + 10^{-35}$, and $N$ satisfies the hypothesis of case \textup{(i)} or of case \textup{(ii)} of Lemma~\ref{lem:Phibound}. Moreover, if $3 \mid N$, then $\nu_{3}(N) \geq 2$.
\end{lemma}

\begin{proof}
If $N$ is quasiperfect, then by Proposition~\ref{prop:quasiperfect-lowerbound} it is an odd square, so every exponent in its factorization is even and case (i) applies; moreover $I(N) = 2 + 1/N$ by Proposition~\ref{prop:perfect} and $1/N < 10^{-35}$ because $N > 10^{35}$ by Proposition~\ref{prop:quasiperfect-lowerbound}.

If $N$ is an odd perfect number, then $I(N) = 2$ by Proposition~\ref{prop:perfect}, and $N = q^{e} s^{2}$ as in Proposition~\ref{prop:odd-perfect-min-factors}. Every prime factor of $s$ occurs in $N$ to an even exponent, and $q \geq 5$ because $q \equiv 1 \pmod{4}$. If $e = 1$, case (ii) applies; if $e \geq 5$, case (i) applies. Since $q \neq 3$, the exponent $\nu_{3}(N)$ is even.
\end{proof}

\section{Odd perfect and quasiperfect numbers}\label{sec:application}

\begin{theorem}\label{thm:main}
Let $N$ be an odd perfect number or a quasiperfect number. Then:
\begin{enumerate}
\item[(a)] $2 < N/\varphi(N) < 2.17372$.
\item[(b)] $105 \nmid N$.
\item[(c)] If $3 \mid N$, then
\begin{equation}\label{eq:main3}
1.654912666\ldots \; = \; \frac{49}{3\pi^{2}} \; < \; \frac{49}{6\pi^{2}} \cdot \frac{N}{\varphi(N)} \; < \; B(N) \; < \; \frac{12}{13} \, I(N) .
\end{equation}
\item[(d)] If $3 \nmid N$, then
\begin{equation}\label{eq:mainno3}
1.823781305\ldots \; = \; \frac{18}{\pi^{2}} \; < \; \frac{9}{\pi^{2}} \cdot \frac{N}{\varphi(N)} \; < \; B(N) \; < \; I(N) .
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) This is Lemma~\ref{lem:Phibound}, which applies by Lemma~\ref{lem:cases}.

(b) If $105 = 3 \cdot 5 \cdot 7$ divided $N$, then $\Phi(N) \geq \tfrac{3}{2} \cdot \tfrac{5}{4} \cdot \tfrac{7}{6} = 2.1875$, contradicting (a).

(c) By (b), there is a prime $t \in \{5, 7\}$ with $t \nmid N$. The prime divisors of $N$ form a finite set of odd primes different from $t$, so, by \eqref{eq:Zdef},
\begin{equation}
C(N) \; < \; \prod_{\substack{p \text{ odd prime} \\ p \neq t}} \frac{p^{2}}{p^{2}-1} \; = \; \frac{\pi^{2}}{8} \Bigl( 1 - \frac{1}{t^{2}} \Bigr) \; \leq \; \frac{\pi^{2}}{8} \cdot \frac{48}{49} \; = \; \frac{6\pi^{2}}{49} .
\end{equation}
By Lemma~\ref{lem:identities} and (a), $B(N) = \Phi(N)/C(N) > \tfrac{49}{6\pi^{2}} \Phi(N) > \tfrac{49}{3\pi^{2}}$. For the upper bound, $\nu_{3}(N) \geq 2$ by Lemma~\ref{lem:cases}. By Propositions~\ref{prop:odd-perfect-min-factors} and~\ref{prop:quasiperfect-lowerbound} and Lemma~\ref{lem:cases}, $N$ has a prime divisor $p \neq 3$ with $\nu_{p}(N) \geq 2$. Lemma~\ref{lem:Bupper} then gives
\begin{equation}
B(N) \; \leq \; I(N) \Bigl( 1 + \frac{1}{12} \Bigr)^{-1} \Bigl( 1 + \frac{1}{p(p+1)} \Bigr)^{-1} \; < \; \frac{12}{13} \, I(N) .
\end{equation}

(d) The least prime factor of $N$ is at least $5$, so Theorem~\ref{thm:Blinear} and (a) give $B(N) > \Phi(N)/Z(5) = \tfrac{9}{\pi^{2}} \Phi(N) > \tfrac{18}{\pi^{2}}$. As in (c), $N$ has a prime divisor $p$ with $\nu_{p}(N) \geq 2$, and Lemma~\ref{lem:Bupper} gives $B(N) \leq I(N) \bigl( 1 + 1/(p(p+1)) \bigr)^{-1} < I(N)$.
\end{proof}

\begin{corollary}\label{cor:opn}
If $N$ is an odd perfect number with $3 \mid N$, then $1.654912666\ldots = \dfrac{49}{3\pi^{2}} < B(N) < \dfrac{24}{13} = 1.846153846\ldots$. If $N$ is an odd perfect number with $3 \nmid N$, then $\dfrac{18}{\pi^{2}} < B(N) < 2$.
\end{corollary}

\begin{proof}
This is Theorem~\ref{thm:main} with $I(N) = 2$.
\end{proof}

\begin{corollary}\label{cor:CA}
Let $N$ be an odd perfect number or a quasiperfect number. If $3 \mid N$, then
\begin{equation}
\frac{13}{12} \; < \; C(N) \, A(N) \; < \; \frac{6\pi^{2}}{49} \; = \; 1.208522987\ldots .
\end{equation}
If $3 \nmid N$, then $1 < C(N) A(N) < \dfrac{\pi^{2}}{9} = 1.096622711\ldots$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:identities}, $C(N) A(N) = I(N)/B(N)$, so the lower bounds follow from the upper bounds for $B(N)$ in Theorem~\ref{thm:main}. For the upper bounds, $A(N) < 1$, and the proof of Theorem~\ref{thm:main} gives $C(N) < 6\pi^{2}/49$ when $3 \mid N$ and $C(N) < Z(5) = \pi^{2}/9$ when $3 \nmid N$.
\end{proof}

\subsection*{Bounds according to $\gcd(15,N)$}

Recall that $\Theta(n) = \sum_{p \mid n} 1/p$. The following bounds, due to Cohen, Hagis and Suryanarayana, are quoted in~\cite{Zelinsky25}.

\begin{proposition}\label{prop:CHS}
Let $N$ be an odd perfect number. Then $0.667450 < \Theta(N) < 0.693148$ if $\gcd(15,N) = 1$, $0.603831 < \Theta(N) < 0.657304$ if $\gcd(15,N) = 3$, $0.647387 < \Theta(N) < 0.678036$ if $\gcd(15,N) = 5$, and $0.596063 < \Theta(N) < 0.673770$ if $\gcd(15,N) = 15$~\cite{Zelinsky25}.
\end{proposition}

\begin{theorem}\label{thm:gcd15}
Let $N$ be an odd perfect number or a quasiperfect number, and let $g = \gcd(15,N)$.
\begin{enumerate}
\item[(a)] We have
\begin{equation}\label{eq:gcd15-lower}
B(N) \; > \; \lambda_{g} \, \frac{N}{\varphi(N)} \; > \; 2 \lambda_{g} , \qquad \text{where } \lambda_{1} = \frac{75}{8\pi^{2}} , \quad \lambda_{3} = \frac{25}{3\pi^{2}} , \quad \lambda_{5} = \frac{9}{\pi^{2}} , \quad \lambda_{15} = \frac{49}{6\pi^{2}} ,
\end{equation}
and $2\lambda_{1} = 1.899772193\ldots$, $2\lambda_{3} = 1.688686394\ldots$, $2\lambda_{5} = 1.823781305\ldots$, $2\lambda_{15} = 1.654912666\ldots$.
\item[(b)] If $N$ is an odd perfect number, then
\begin{equation}\label{eq:gcd15-upper}
B(N) \; < \; \begin{cases}
\tfrac{4}{3} \exp\bigl( 0.657304 - \tfrac{1}{3} \bigr) \; < \; 1.84348 & \text{if } g = 3 , \\[2pt]
\tfrac{6}{5} \exp\bigl( 0.678036 - \tfrac{1}{5} \bigr) \; < \; 1.93549 & \text{if } g = 5 , \\[2pt]
\tfrac{8}{5} \exp\bigl( 0.673770 - \tfrac{8}{15} \bigr) \; < \; 1.84125 & \text{if } g = 15 .
\end{cases}
\end{equation}
\item[(c)] If $N$ is an odd perfect number, then, with $\delta$ and $\varepsilon$ as in Lemma~\ref{lem:delta},
\begin{equation}\label{eq:gcd15-lower-T}
B(N) \; > \; \begin{cases}
\exp\bigl( 0.667450 - \delta + \varepsilon(3) + \varepsilon(5) \bigr) \; > \; 1.90281 & \text{if } g = 1 , \\[2pt]
\exp\bigl( 0.603831 - \delta + \varepsilon(5) \bigr) \; > \; 1.70584 & \text{if } g = 3 , \\[2pt]
\exp\bigl( 0.647387 - \delta + \varepsilon(3) \bigr) \; > \; 1.83233 & \text{if } g = 5 , \\[2pt]
\exp\bigl( 0.596063 - \delta + \varepsilon(7) \bigr) \; > \; 1.67856 & \text{if } g = 15 .
\end{cases}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By Lemma~\ref{lem:identities} and Theorem~\ref{thm:main}(a), $B(N) = \Phi(N)/C(N)$ and $\Phi(N) > 2$, so it suffices to show that $C(N) < 1/\lambda_{g}$. If $g = 1$, the least prime factor of $N$ is at least $7$, and Theorem~\ref{thm:Blinear} gives $C(N) < Z(7) = \zeta(2) \cdot \tfrac{3}{4} \cdot \tfrac{8}{9} \cdot \tfrac{24}{25} = 8\pi^{2}/75$. If $g = 3$, the prime divisors of $N$ form a finite set of odd primes different from $5$, so $C(N) < \tfrac{\pi^{2}}{8} \bigl( 1 - \tfrac{1}{25} \bigr) = 3\pi^{2}/25$. If $g = 5$, the least prime factor of $N$ is at least $5$, so $C(N) < Z(5) = \pi^{2}/9$. If $g = 15$, then $7 \nmid N$ by Theorem~\ref{thm:main}(b), so $C(N) < \tfrac{\pi^{2}}{8} \bigl( 1 - \tfrac{1}{49} \bigr) = 6\pi^{2}/49$.

(b) Since $\log(1+x) < x$ for $x > 0$, every term of the sum $\sum_{p \mid N} \bigl( 1/p - \log(1 + 1/p) \bigr)$ is positive, and therefore
\begin{equation}
\log B(N) \; = \; \Theta(N) - \sum_{p \mid N} \Bigl( \frac{1}{p} - \log\Bigl( 1 + \frac{1}{p} \Bigr) \Bigr) \; \leq \; \Theta(N) - \sum_{p \mid g} \Bigl( \frac{1}{p} - \log\Bigl( 1 + \frac{1}{p} \Bigr) \Bigr) .
\end{equation}
The bounds follow from Proposition~\ref{prop:CHS}, the last sum being $\tfrac{1}{3} - \log\tfrac{4}{3}$ for $g = 3$, $\tfrac{1}{5} - \log\tfrac{6}{5}$ for $g = 5$, and the sum of these two for $g = 15$.

(c) The prime divisors of $N$ form a finite set of odd primes that contains neither $3$ nor $5$ if $g = 1$, does not contain $5$ if $g = 3$, does not contain $3$ if $g = 5$, and does not contain $7$ if $g = 15$, the last by Theorem~\ref{thm:main}(b). Since every $\varepsilon(p)$ is positive, \eqref{eq:delta} gives $\sum_{p \mid N} \varepsilon(p) < \delta - \varepsilon(3) - \varepsilon(5)$, $\delta - \varepsilon(5)$, $\delta - \varepsilon(3)$ and $\delta - \varepsilon(7)$ in the four cases, respectively. The bounds follow from \eqref{eq:logBT} and the lower bounds of Proposition~\ref{prop:CHS}; numerically, $\delta - \varepsilon(3) - \varepsilon(5) = 0.0241172\ldots$, $\delta - \varepsilon(5) = 0.0697685\ldots$, $\delta - \varepsilon(3) = 0.0417956\ldots$ and $\delta - \varepsilon(7) = 0.0781212\ldots$.
\end{proof}

\begin{corollary}\label{cor:CA-gcd15}
Let $N$ be an odd perfect number and let $g = \gcd(15,N)$. Then
\begin{equation}\label{eq:CA-gcd15}
\log C(N) + \log A(N) \; = \; \log 2 - \Theta(N) + \sum_{p \mid N} \varepsilon(p) ,
\end{equation}
and
\begin{equation}
\begin{aligned}
1 \; &< \; C(N) \, A(N) \; < \; 1.05108 && \text{if } g = 1 , \\
1.08490 \; &< \; C(N) \, A(N) \; < \; 1.17245 && \text{if } g = 3 , \\
1.03333 \; &< \; C(N) \, A(N) \; < \; 1.09151 && \text{if } g = 5 , \\
1.08621 \; &< \; C(N) \, A(N) \; < \; 1.19150 && \text{if } g = 15 .
\end{aligned}
\end{equation}
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:identities}, $\log C(N) + \log A(N) = \log I(N) - \log B(N)$, and $I(N) = 2$. Substituting \eqref{eq:logBT} gives \eqref{eq:CA-gcd15}. The numerical bounds follow from $C(N) A(N) = 2/B(N)$ and the bounds for $B(N)$ in Theorems~\ref{thm:main} and~\ref{thm:gcd15}.
\end{proof}

The numerical values in Theorem~\ref{thm:gcd15} and Corollary~\ref{cor:CA-gcd15} were evaluated with \texttt{mpmath} at $40$ decimal digits; see Experiment J in Section~\ref{sh:sec:experiments}. Table~\ref{tab:gcd15} collects the bounds of Proposition~\ref{prop:CHS} and of Theorems~\ref{thm:main} and~\ref{thm:gcd15}.

\begin{table}[ht]
\caption{Bounds according to $g = \gcd(15,N)$: the bounds for $\Theta(N)$ quoted in~\cite{Zelinsky25} for an odd perfect number $N$, and the bounds for $B(N)$ of Theorems~\ref{thm:main} and~\ref{thm:gcd15}.}
\label{tab:gcd15}
\begin{tabular}{@{}rccc@{}}
\toprule
$g$ & $\Theta(N)$, $N$ odd perfect & $B(N)$, $N$ odd perfect & $B(N)$, $N$ quasiperfect \\
\midrule
$1$  & $0.667450 < \Theta(N) < 0.693148$ & $1.90281 < B(N) < 2$       & $1.899772 < B(N) < I(N)$ \\
$3$  & $0.603831 < \Theta(N) < 0.657304$ & $1.70584 < B(N) < 1.84348$ & $1.688686 < B(N) < \tfrac{12}{13} I(N)$ \\
$5$  & $0.647387 < \Theta(N) < 0.678036$ & $1.83233 < B(N) < 1.93549$ & $1.823781 < B(N) < I(N)$ \\
$15$ & $0.596063 < \Theta(N) < 0.673770$ & $1.67856 < B(N) < 1.84125$ & $1.654912 < B(N) < \tfrac{12}{13} I(N)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{The abundancy index of $n \operatorname{rad}(n)$}\label{sec:rad}

For a positive integer $n$, let $\operatorname{rad}(n) = \prod_{p \mid n} p$ denote the product of the distinct prime divisors of $n$.

\begin{theorem}\label{thm:rad}
For every integer $n > 1$,
\begin{equation}\label{eq:rad-identity}
I\bigl( n \operatorname{rad}(n) \bigr) \; = \; I(n) \prod_{p \mid n} \Bigl( 1 + \frac{1}{p \, \sigma\bigl(p^{\nu_{p}(n)}\bigr)} \Bigr) \; \leq \; I(n) \prod_{p \mid n} \Bigl( 1 + \frac{1}{p(p+1)} \Bigr) ,
\end{equation}
with equality if and only if $n$ is squarefree. Moreover, $I\bigl( n \operatorname{rad}(n) \bigr) < n/\varphi(n)$.
\end{theorem}

\begin{proof}
Let $p$ be a prime and $a \geq 1$ an integer. Since $\sigma(p^{a+1}) = p \, \sigma(p^{a}) + 1$,
\begin{equation}
\frac{I(p^{a+1})}{I(p^{a})} \; = \; \frac{\sigma(p^{a+1})}{p \, \sigma(p^{a})} \; = \; 1 + \frac{1}{p \, \sigma(p^{a})} .
\end{equation}
We have $\nu_{p}\bigl(n \operatorname{rad}(n)\bigr) = \nu_{p}(n) + 1$ for every prime $p \mid n$, and $n \operatorname{rad}(n)$ has the same prime divisors as $n$, so the multiplicativity of $I$ gives the identity in \eqref{eq:rad-identity}. Since $\sigma(p^{a}) \geq p + 1$, with equality if and only if $a = 1$, the inequality in \eqref{eq:rad-identity} follows, with equality if and only if $\nu_{p}(n) = 1$ for every $p \mid n$. Finally, Proposition~\ref{prop:abundancy-bound} applied to $n \operatorname{rad}(n)$ gives $I\bigl( n \operatorname{rad}(n) \bigr) < \Phi\bigl( n \operatorname{rad}(n) \bigr) = \Phi(n)$.
\end{proof}

\begin{theorem}\label{thm:rad-application}
Let
\begin{equation}\label{eq:kappa}
\kappa \; = \; \prod_{p \text{ odd prime}} \Bigl( 1 + \frac{1}{p(p^{2}+p+1)} \Bigr) \; = \; \frac{84 \, \zeta(3)}{\pi^{4}} \; = \; 1.036584766\ldots .
\end{equation}
\begin{enumerate}
\item[(a)] If $N$ is a quasiperfect number, then $I\bigl( N \operatorname{rad}(N) \bigr) < \kappa \, I(N) < 2.07317$.
\item[(b)] If $N$ is an odd perfect number, then $I\bigl( N \operatorname{rad}(N) \bigr) < \dfrac{31}{30} \, \kappa \, I(N) < 2.14228$.
\end{enumerate}
\end{theorem}

\begin{proof}
For every prime $p$,
\begin{equation}
1 + \frac{1}{p(p^{2}+p+1)} \; = \; \frac{I(p^{3})}{I(p^{2})} \; = \; \frac{1 - p^{-4}}{1 - p^{-3}} .
\end{equation}
By Proposition~\ref{prop:zeta}, $\prod_{p \text{ odd prime}} (1 - p^{-4}) = \dfrac{16}{15 \, \zeta(4)} = \dfrac{96}{\pi^{4}}$, and by \eqref{eq:P3}, $\prod_{p \text{ odd prime}} (1 - p^{-3}) = P_{3} = \dfrac{8}{7 \zeta(3)}$. Dividing gives the evaluation in \eqref{eq:kappa}.

(a) By Proposition~\ref{prop:quasiperfect-lowerbound}, $N$ is odd and $\nu_{p}(N) \geq 2$ for every prime $p \mid N$, so $\sigma\bigl(p^{\nu_{p}(N)}\bigr) \geq p^{2}+p+1$. By Theorem~\ref{thm:rad},
\begin{equation}
I\bigl( N \operatorname{rad}(N) \bigr) \; \leq \; I(N) \prod_{p \mid N} \Bigl( 1 + \frac{1}{p(p^{2}+p+1)} \Bigr) \; < \; \kappa \, I(N) ,
\end{equation}
the second inequality holding because the prime divisors of $N$ form a finite set of odd primes and every factor exceeds $1$. Since $I(N) = 2 + 1/N \leq 2 + 10^{-35}$, we obtain $\kappa \, I(N) < 2.07317$.

(b) By Lemma~\ref{lem:cases}, either $\nu_{p}(N) \geq 2$ for every prime $p \mid N$, in which case the argument of (a) gives $I\bigl( N \operatorname{rad}(N) \bigr) < \kappa \, I(N)$, or there is exactly one prime $q \mid N$ with $\nu_{q}(N) = 1$, where $q \geq 5$, and $\nu_{p}(N) \geq 2$ for every other prime $p \mid N$. In the second case, Theorem~\ref{thm:rad} gives
\begin{equation}
I\bigl( N \operatorname{rad}(N) \bigr) \; \leq \; I(N) \Bigl( 1 + \frac{1}{q(q+1)} \Bigr) \prod_{\substack{p \mid N \\ p \neq q}} \Bigl( 1 + \frac{1}{p(p^{2}+p+1)} \Bigr) \; < \; \frac{31}{30} \, \kappa \, I(N) ,
\end{equation}
since $1 + 1/(q(q+1)) \leq 31/30$ for $q \geq 5$. In both cases $I(N) = 2$ and $\tfrac{31}{30} \kappa \cdot 2 = 2.1422751\ldots < 2.14228$.
\end{proof}

\section{The functions $\sigma^{\pm}$, $\varphi^{+}$ and $\psi^{+}$}\label{sec:SA}

S\'andor and Atanassov~\cite{SandorAtanassov24} introduced, for a multiplicative function $f$, the functions obtained by shifting each local factor of $f$ by one unit; the functions $\varphi^{+}$ and $\sigma^{+}$ were studied further by Mandal~\cite{Mandal25}. Let $\psi(n) = n \prod_{p \mid n} (1 + 1/p) = n B(n)$ denote the Dedekind function. For $n > 1$ and $f \in \{ \sigma, \varphi, \psi \}$ put
\begin{equation}\label{eq:SAdef}
f^{+}(n) \; = \; \prod_{p \mid n} \Bigl( f\bigl( p^{\nu_{p}(n)} \bigr) + 1 \Bigr) , \qquad f^{-}(n) \; = \; \prod_{p \mid n} \Bigl( f\bigl( p^{\nu_{p}(n)} \bigr) - 1 \Bigr) ,
\end{equation}
and $f^{+}(1) = f^{-}(1) = 1$. These functions are different from the shifted abundancy indices $I^{+}$ and $I^{-}$ of Section~\ref{sh:sec:intro}, in which every divisor, and not every local factor, is shifted.

\begin{proposition}\label{prop:SA-identities}
Let $n > 1$ and write $a_{p} = \nu_{p}(n)$. Then
\begin{equation}\label{eq:SA-minus}
\sigma^{-}(n) \; = \; \operatorname{rad}(n) \, \sigma\Bigl( \frac{n}{\operatorname{rad}(n)} \Bigr) , \qquad \text{that is,} \qquad \frac{\sigma^{-}(n)}{n} \; = \; I\Bigl( \frac{n}{\operatorname{rad}(n)} \Bigr) ,
\end{equation}
and
\begin{equation}\label{eq:SA-ratios}
\begin{aligned}
\frac{\sigma^{+}(n)}{\sigma(n)} \; &= \; \prod_{p \mid n} \Bigl( 1 + \frac{1}{\sigma(p^{a_{p}})} \Bigr) , &
\frac{\sigma(n)}{\sigma^{-}(n)} \; &= \; \prod_{p \mid n} \Bigl( 1 + \frac{1}{p \, \sigma(p^{a_{p}-1})} \Bigr) , \\
\frac{\psi^{+}(n)}{\psi(n)} \; &= \; \prod_{p \mid n} \Bigl( 1 + \frac{1}{p^{a_{p}-1}(p+1)} \Bigr) , &
\frac{\varphi^{+}(n)}{\varphi(n)} \; &= \; \prod_{p \mid n} \Bigl( 1 + \frac{1}{p^{a_{p}-1}(p-1)} \Bigr) .
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
For a prime $p$ and an integer $a \geq 1$ we have $\sigma(p^{a}) - 1 = p + \cdots + p^{a} = p \, \sigma(p^{a-1})$. Multiplying over the prime divisors of $n$ gives $\sigma^{-}(n) = \operatorname{rad}(n) \, \sigma\bigl( n/\operatorname{rad}(n) \bigr)$, and dividing by $n$ gives \eqref{eq:SA-minus}. The identities \eqref{eq:SA-ratios} follow from \eqref{eq:SAdef} and the multiplicativity of $\sigma$, $\psi$ and $\varphi$, using $\sigma(p^{a}) - 1 = p \, \sigma(p^{a-1})$, $\psi(p^{a}) = p^{a-1}(p+1)$ and $\varphi(p^{a}) = p^{a-1}(p-1)$.
\end{proof}

\begin{theorem}\label{thm:SA}
Let
\begin{equation}\label{eq:rho-theta}
\rho \; = \; \prod_{p \text{ odd prime}} \Bigl( 1 + \frac{1}{p(p+1)} \Bigr) \; = \; \frac{\pi^{2}}{7 \zeta(3)} \; = \; 1.172942380\ldots , \qquad
\theta \; = \; \prod_{p \text{ odd prime}} \Bigl( 1 + \frac{1}{p(p-1)} \Bigr) \; = \; \frac{105 \, \zeta(3)}{\pi^{4}} \; = \; 1.295730957\ldots .
\end{equation}
\begin{enumerate}
\item[(a)] Let $n > 1$ be an odd integer with $\nu_{p}(n) \geq 2$ for every prime $p \mid n$; in particular, let $n$ be a quasiperfect number. Then
\begin{equation}\label{eq:SA-a}
\frac{\sigma(n)}{\rho} \; < \; \sigma^{-}(n) \; < \; \sigma(n) \; < \; \sigma^{+}(n) \; < \; \rho \, \sigma(n) , \qquad \psi(n) \; < \; \psi^{+}(n) \; < \; \rho \, \psi(n) , \qquad \varphi(n) \; < \; \varphi^{+}(n) \; < \; \theta \, \varphi(n) .
\end{equation}
\item[(b)] Let $N$ be an odd perfect number. Then
\begin{equation}\label{eq:SA-b}
\frac{5}{6\rho} \, \sigma(N) \; < \; \sigma^{-}(N) \; < \; \sigma(N) \; < \; \sigma^{+}(N) \; < \; \frac{7\rho}{6} \, \sigma(N) , \qquad \psi^{+}(N) \; < \; \frac{7\rho}{6} \, \psi(N) , \qquad \varphi^{+}(N) \; < \; \frac{5\theta}{4} \, \varphi(N) ,
\end{equation}
where $5/(6\rho) = 0.710463998\ldots$, $7\rho/6 = 1.368432777\ldots$ and $5\theta/4 = 1.619663697\ldots$.
\end{enumerate}
\end{theorem}

\begin{proof}
For every prime $p$ we have $1 + \dfrac{1}{p(p+1)} = \dfrac{1 - p^{-3}}{1 - p^{-2}}$, so, by \eqref{eq:P3} and \eqref{eq:Zdef}, $\rho = P_{3} \, Z(3) = \dfrac{8}{7\zeta(3)} \cdot \dfrac{\pi^{2}}{8}$. Likewise $1 + \dfrac{1}{p(p-1)} = \dfrac{1 + p^{-3}}{1 - p^{-2}} = \dfrac{1 - p^{-6}}{(1 - p^{-3})(1 - p^{-2})}$, so, by Proposition~\ref{prop:zeta}, the product over all primes equals $\zeta(2)\zeta(3)/\zeta(6) = 315 \, \zeta(3)/(2\pi^{4})$; removing the factor $3/2$ at $p = 2$ gives the value of $\theta$.

(a) Let $p \mid n$ and $a = \nu_{p}(n) \geq 2$. Then $\sigma(p^{a}) \geq p^{2}+p+1 > p(p+1)$, $p \, \sigma(p^{a-1}) \geq p(p+1)$, $p^{a-1}(p+1) \geq p(p+1)$ and $p^{a-1}(p-1) \geq p(p-1)$. Hence each factor of the first three products in \eqref{eq:SA-ratios} is greater than $1$ and at most $1 + 1/(p(p+1))$, and each factor of the fourth is greater than $1$ and at most $1 + 1/(p(p-1))$. The prime divisors of $n$ form a finite nonempty set of odd primes, so the first three products lie strictly between $1$ and $\rho$ and the fourth strictly between $1$ and $\theta$, which is \eqref{eq:SA-a}. A quasiperfect number is an odd square by Proposition~\ref{prop:quasiperfect-lowerbound}.

(b) By Lemma~\ref{lem:cases}, either $\nu_{p}(N) \geq 2$ for every $p \mid N$, in which case (a) applies and gives \eqref{eq:SA-b}, or there is exactly one prime $q \mid N$ with $\nu_{q}(N) = 1$, where $q \geq 5$. In the second case the factors of the four products in \eqref{eq:SA-ratios} at $q$ are $1 + 1/(q+1) \leq 7/6$, $1 + 1/q \leq 6/5$, $1 + 1/(q+1) \leq 7/6$ and $1 + 1/(q-1) \leq 5/4$, respectively, and the products of the remaining factors are bounded as in (a). All factors exceed $1$, which gives the inequalities $\sigma^{-}(N) < \sigma(N) < \sigma^{+}(N)$.
\end{proof}

\begin{corollary}\label{cor:SA-rad}
If $N$ is a quasiperfect number, then
\begin{equation}
1.705113595\ldots \; = \; \frac{14 \, \zeta(3)}{\pi^{2}} \; < \; \frac{I(N)}{\rho} \; < \; I\Bigl( \frac{N}{\operatorname{rad}(N)} \Bigr) \; < \; I(N) \; < \; I\bigl( N \operatorname{rad}(N) \bigr) \; < \; \kappa \, I(N) .
\end{equation}
If $N$ is an odd perfect number, then
\begin{equation}
1.420927996\ldots \; = \; \frac{5}{3\rho} \; < \; I\Bigl( \frac{N}{\operatorname{rad}(N)} \Bigr) \; < \; 2 \; < \; I\bigl( N \operatorname{rad}(N) \bigr) \; < \; \frac{31}{15} \, \kappa .
\end{equation}
\end{corollary}

\begin{proof}
By \eqref{eq:SA-minus}, $I\bigl( N/\operatorname{rad}(N) \bigr) = \sigma^{-}(N)/N$, so the bounds for $I\bigl( N/\operatorname{rad}(N) \bigr)$ follow from Theorem~\ref{thm:SA} and $\sigma(N)/N = I(N)$, with $I(N) > 2$ in the quasiperfect case and $I(N) = 2$ in the odd perfect case. The bounds for $I\bigl( N \operatorname{rad}(N) \bigr)$ are Theorems~\ref{thm:rad} and~\ref{thm:rad-application}.
\end{proof}

\section{The least prime factor and the number of prime factors}\label{sec:least}

In this section $\pi(x)$ denotes the number of primes not exceeding $x$, and $\gamma$ denotes Euler's constant. Lower bounds for the number of distinct prime factors of an odd perfect number in terms of its least prime factor, based on estimates for the distribution of primes, go back to Norton~\cite{Norton60}. We use the following explicit estimates of Rosser and Schoenfeld.

\begin{proposition}\label{prop:RS}
For every real $x > 1$,
\begin{equation}\label{eq:RS-product}
e^{\gamma} (\log x) \Bigl( 1 - \frac{1}{2 \log^{2} x} \Bigr) \; < \; \prod_{p \leq x} \frac{p}{p-1} \; < \; e^{\gamma} (\log x) \Bigl( 1 + \frac{1}{\log^{2} x} \Bigr) .
\end{equation}
Moreover, $\pi(x) > x/\log x$ for $x \geq 17$ and $\pi(x) < 1.25506 \, x/\log x$ for $x > 1$~\cite{RS62}.
\end{proposition}

\begin{theorem}\label{thm:least}
Let $n$ be an odd integer with $I(n) \geq 2$, with exactly $k$ distinct prime factors and with least prime factor $p_{1}$. Let $y$ be the $k$-th term of the increasing sequence of all primes not less than $p_{1}$, and let $L = \log(p_{1}-1)$. Then
\begin{equation}\label{eq:least-y}
y \; > \; X , \qquad \text{where } X \; = \; (p_{1}-1)^{2} \exp\Bigl( - \frac{2}{L} \Bigr) ,
\end{equation}
and
\begin{equation}\label{eq:least-k}
k \; \geq \; \pi(X) - \pi(p_{1}-1) + 1 .
\end{equation}
If $p_{1} \geq 11$, then
\begin{equation}\label{eq:least-k-explicit}
k \; > \; \frac{X}{\log X} - 1.25506 \, \frac{p_{1}-1}{\log(p_{1}-1)} + 1 .
\end{equation}
\end{theorem}

\begin{proof}
Let $p_{1} < \cdots < p_{k}$ be the prime factors of $n$ and let $q_{1} < q_{2} < \cdots$ be the primes not less than $p_{1}$, so that $q_{1} = p_{1}$ and $q_{k} = y$. Then $p_{i} \geq q_{i}$ for every $i$, and since $x/(x-1)$ is decreasing for $x > 1$, Proposition~\ref{prop:abundancy-bound} gives
\begin{equation}
2 \; \leq \; I(n) \; < \; \prod_{i=1}^{k} \frac{p_{i}}{p_{i}-1} \; \leq \; \prod_{i=1}^{k} \frac{q_{i}}{q_{i}-1} \; = \; \frac{\prod_{p \leq y} p/(p-1)}{\prod_{p \leq p_{1}-1} p/(p-1)} .
\end{equation}
Since $p_{1} - 1 \geq 2$, both bounds of \eqref{eq:RS-product} apply, the lower one at $x = p_{1}-1$ and the upper one at $x = y$. Writing $t = \log y$, we obtain
\begin{equation}
2 e^{\gamma} \Bigl( L - \frac{1}{2L} \Bigr) \; < \; 2 \prod_{p \leq p_{1}-1} \frac{p}{p-1} \; < \; \prod_{p \leq y} \frac{p}{p-1} \; < \; e^{\gamma} \Bigl( t + \frac{1}{t} \Bigr) ,
\end{equation}
that is, $t + 1/t > 2L - 1/L$. Since $y \geq p_{1} > p_{1} - 1$, we have $t > L > 0$ and hence $1/t < 1/L$. Therefore $t > 2L - 2/L$, which is \eqref{eq:least-y}.

The primes not exceeding $y$ are the primes not exceeding $p_{1}-1$ together with $q_{1}, \dots, q_{k}$, so $\pi(y) = \pi(p_{1}-1) + k$. Since $X < y$ and $y$ is prime, $\pi(X) \leq \pi(y) - 1$, which gives \eqref{eq:least-k}.

Finally, $X$ is increasing in $p_{1}$, and for $p_{1} = 11$ we have $X = 100 \exp(-2/\log 10) = 41.954\ldots \geq 17$. Hence, for $p_{1} \geq 11$, Proposition~\ref{prop:RS} gives $\pi(X) > X/\log X$ and $\pi(p_{1}-1) < 1.25506 \, (p_{1}-1)/\log(p_{1}-1)$, and \eqref{eq:least-k-explicit} follows from \eqref{eq:least-k}.
\end{proof}

\begin{corollary}\label{cor:least}
Let $N$ be an odd perfect number or a quasiperfect number with exactly $k$ distinct prime factors and least prime factor $p_{1}$. Then \eqref{eq:least-y} and \eqref{eq:least-k} hold for $N$, and \eqref{eq:least-k-explicit} holds if $p_{1} \geq 11$. For example, if $p_{1} = 101$, then $X = 6477.21\ldots$, and \eqref{eq:least-k-explicit} gives $k \geq 712$, while \eqref{eq:least-k} gives $k \geq \pi(6477) - \pi(100) + 1 = 816$.
\end{corollary}

\begin{proof}
By Propositions~\ref{prop:perfect} and~\ref{prop:quasiperfect-lowerbound}, $N$ is odd and $I(N) \geq 2$, so Theorem~\ref{thm:least} applies. For $p_{1} = 101$ we have $L = \log 100$ and $X = 10^{4} \exp(-2/\log 100) = 6477.21\ldots$; the right-hand side of \eqref{eq:least-k-explicit} equals $711.80\ldots$, and $\pi(6477) = 840$, $\pi(100) = 25$.
\end{proof}

For $p_{1} = 3, 5, 7, 11, 13, 17, 19, 23$, the right-hand side of \eqref{eq:least-k} equals $0, 1, 3, 10, 14, 25, 31, 47$, respectively. An odd perfect number has at least ten distinct prime factors~\cite{Nil15}, and at least twelve if it is not divisible by $3$~\cite{nielsen2007}; hence, for odd perfect numbers, among these values of $p_{1}$, \eqref{eq:least-k} exceeds these bounds exactly for $p_{1} \in \{13, 17, 19, 23\}$.

\section{Bounds for the prime factors in terms of their number}\label{sec:primes}

Theorem~\ref{thm:least} bounds the number of distinct prime factors from below in terms of the least prime factor. In this section we bound each prime factor from above in terms of the number of distinct prime factors and of the smaller prime factors, by comparing the prime factors, in increasing order, with consecutive odd integers.

\begin{lemma}\label{lem:telescope}
Let $q \geq 3$ be an odd integer and let $s \geq 1$ be an integer. Then
\begin{equation}\label{eq:telescope}
\prod_{t=0}^{s-1} \Bigl( \frac{q+2t}{q+2t-1} \Bigr)^{2} \; < \; \frac{q+2s-2}{q-2} .
\end{equation}
\end{lemma}

\begin{proof}
For every real $x > 2$ we have $x(x-2) < (x-1)^{2}$, hence $x^{2}(x-2) < x(x-1)^{2}$, that is, $\bigl( x/(x-1) \bigr)^{2} < x/(x-2)$. Applying this with $x = q+2t$ for $t = 0, \dots, s-1$ and multiplying gives
\begin{equation}
\prod_{t=0}^{s-1} \Bigl( \frac{q+2t}{q+2t-1} \Bigr)^{2} \; < \; \prod_{t=0}^{s-1} \frac{q+2t}{q+2t-2} \; = \; \frac{q+2s-2}{q-2} ,
\end{equation}
the last product telescoping because the denominator of the factor with index $t$ is the numerator of the factor with index $t-1$.
\end{proof}

\begin{theorem}\label{thm:primes}
Let $n$ be an odd integer with $I(n) \geq 2$ and with prime factors $p_{1} < \cdots < p_{k}$. Let $1 \leq i \leq k$, put $m_{i} = \prod_{j < i} p_{j}^{\nu_{p_{j}}(n)}$, so that $m_{1} = 1$, and suppose that $I(m_{i}) < 2$. Then
\begin{equation}\label{eq:primes}
p_{i} \; < \; 2 + \frac{2 (k-i+1) \, I(m_{i})^{2}}{4 - I(m_{i})^{2}} .
\end{equation}
Moreover,
\begin{equation}\label{eq:primes-simple}
p_{i} \; < \; 1 + \frac{1}{\bigl( 2/I(m_{i}) \bigr)^{1/(k-i+1)} - 1} .
\end{equation}
\end{theorem}

\begin{proof}
Put $s = I(m_{i})$ and $u = n/m_{i}$. The integers $m_{i}$ and $u$ are coprime, the prime factors of $u$ are $p_{i} < \cdots < p_{k}$, and $I(n) = I(m_{i}) \, I(u)$ by the multiplicativity of $I$. Hence, by Proposition~\ref{prop:abundancy-bound},
\begin{equation}\label{eq:primes-tail}
\frac{2}{s} \; \leq \; \frac{I(n)}{I(m_{i})} \; = \; I(u) \; < \; \prod_{j=i}^{k} \frac{p_{j}}{p_{j}-1} .
\end{equation}
The primes $p_{i} < \cdots < p_{k}$ are odd, so $p_{i+t} \geq p_{i} + 2t$ for $0 \leq t \leq k-i$. Since $x/(x-1)$ is decreasing for $x > 1$,
\begin{equation}
\prod_{j=i}^{k} \frac{p_{j}}{p_{j}-1} \; \leq \; \prod_{t=0}^{k-i} \frac{p_{i}+2t}{p_{i}+2t-1} .
\end{equation}
Squaring \eqref{eq:primes-tail} and applying Lemma~\ref{lem:telescope} with $q = p_{i}$ and with $k-i+1$ factors gives
\begin{equation}
\frac{4}{s^{2}} \; < \; \frac{p_{i} + 2(k-i)}{p_{i}-2} .
\end{equation}
Since $p_{i} - 2 > 0$, this is $4 (p_{i} - 2) < s^{2} \bigl( p_{i} + 2(k-i) \bigr)$, that is, $p_{i} (4 - s^{2}) < 8 + 2 s^{2} (k-i)$. Since $s < 2$, we may divide by $4 - s^{2} > 0$, and, writing $8 = 2(4 - s^{2}) + 2 s^{2}$, we obtain \eqref{eq:primes}.

For \eqref{eq:primes-simple}, every factor of the product in \eqref{eq:primes-tail} is at most $p_{i}/(p_{i}-1)$, so $2/s < \bigl( p_{i}/(p_{i}-1) \bigr)^{k-i+1}$. Since $2/s > 1$, this gives $1 + 1/(p_{i}-1) > (2/s)^{1/(k-i+1)} > 1$, which is \eqref{eq:primes-simple}.
\end{proof}

\begin{corollary}\label{cor:primes}
Let $n$ be an odd integer with $I(n) \geq 2$ and with prime factors $p_{1} < \cdots < p_{k}$.
\begin{enumerate}
\item[(a)] We have $p_{1} < \dfrac{2k}{3} + 2$ and $p_{1} < 1 + \dfrac{1}{2^{1/k} - 1} < 1 + \dfrac{k}{\log 2}$.
\item[(b)] If $k \geq 2$, then
\begin{equation}\label{eq:primes-second}
p_{2} \; < \; 2 + \frac{2 (k-1) \, p_{1}^{2}}{(p_{1}-2)(3p_{1}-2)} ;
\end{equation}
in particular, $p_{2} < 2 + \dfrac{18(k-1)}{7}$ if $p_{1} = 3$.
\item[(c)] Let $1 \leq i \leq k$ and $\Phi_{i} = \prod_{j < i} p_{j}/(p_{j}-1)$, so that $\Phi_{1} = 1$. If $\Phi_{i} < 2$, then
\begin{equation}\label{eq:primes-Phi}
p_{i} \; < \; 2 + \frac{2 (k-i+1) \, \Phi_{i}^{2}}{4 - \Phi_{i}^{2}} .
\end{equation}
\end{enumerate}
\end{corollary}

\begin{proof}
The function $s \mapsto s^{2}/(4 - s^{2})$ is increasing on $[0,2)$. If $i \geq 2$, then $I(m_{i}) < \Phi_{i}$ by Proposition~\ref{prop:abundancy-bound}, and $I(m_{1}) = \Phi_{1} = 1$. Hence, if $\Phi_{i} < 2$, then $I(m_{i}) < 2$ and \eqref{eq:primes} gives \eqref{eq:primes-Phi}, which is (c). For (a), take $i = 1$ in \eqref{eq:primes} and \eqref{eq:primes-simple}, where $I(m_{1}) = 1$; the last inequality of (a) holds because $2^{1/k} - 1 = e^{(\log 2)/k} - 1 > (\log 2)/k$. For (b), take $i = 2$ in (c): here $\Phi_{2} = p_{1}/(p_{1}-1) \leq 3/2 < 2$ and $4 - \Phi_{2}^{2} = (p_{1}-2)(3p_{1}-2)/(p_{1}-1)^{2}$.
\end{proof}

The bound $p_{1} < 2k/3 + 2$ for the least prime factor of an odd perfect number with $k$ distinct prime factors is due to Gr\"un~\cite{Grun52}.

\begin{corollary}\label{cor:primes-N}
Let $N$ be an odd perfect number or a quasiperfect number with prime factors $p_{1} < \cdots < p_{k}$, and let $m_{i} = \prod_{j < i} p_{j}^{\nu_{p_{j}}(N)}$ for $1 \leq i \leq k$. Then $I(m_{i}) < 2$ and \eqref{eq:primes} and \eqref{eq:primes-simple} hold for every $i$ with $1 \leq i \leq k$. In particular, the statements of Corollary~\ref{cor:primes} hold for $N$.
\end{corollary}

\begin{proof}
By Propositions~\ref{prop:perfect} and~\ref{prop:quasiperfect-lowerbound}, $N$ is odd and $I(N) \geq 2$. The integer $m_{i}$ is a proper divisor of $N$, because $p_{k} \nmid m_{i}$. If $N$ is quasiperfect, then $\sigma(m_{i}) < 2 m_{i}$ by Proposition~\ref{prop:quasiperfect-facts}. If $N$ is an odd perfect number, then $I(N) = I(m_{i}) \, I(N/m_{i})$ with $N/m_{i} > 1$ coprime to $m_{i}$, so $I(N/m_{i}) > 1$ and $I(m_{i}) < I(N) = 2$. In both cases $I(m_{i}) < 2$, and Theorem~\ref{thm:primes} applies.
\end{proof}

\section{The reciprocals of the prime divisors of a quasiperfect number}\label{sec:bound}

If $N$ is an odd perfect number, then $\sum_{p\mid N} 1/p < \log 2$~\cite{Cohen78}; see also~\cite{Zelinsky25}. We prove the corresponding statement for quasiperfect numbers.

\begin{lemma}\label{lem:log1xx2}
For every real $x$ with $0 < x < 1$, $\log(1+x+x^{2}) > x$.
\end{lemma}

\begin{proof}
Let $g(x) = \log(1+x+x^{2}) - x$ for $x\in[0,1)$. Then $g(0)=0$ and
\[
g'(x) \; = \; \frac{1+2x}{1+x+x^{2}} - 1 \; = \; \frac{x(1-x)}{1+x+x^{2}} ,
\]
which is positive for $x\in(0,1)$. Hence $g(x) > 0$ for every $x\in(0,1)$.
\end{proof}

\begin{theorem}\label{prop:quasi-log-bound}
If $N$ is a quasiperfect number, then
\begin{equation}
\log B(N) \; < \; \sum_{p\mid N} \frac{1}{p} \; < \; \log I(N) \; = \; \log \Bigl( 2 + \frac{1}{N} \Bigr) .
\end{equation}
In particular, $\sum_{p \mid N} 1/p > \log\bigl(49/(3\pi^{2})\bigr) = 0.503748237\ldots$ if $3 \mid N$, and $\sum_{p \mid N} 1/p > \log\bigl(18/\pi^{2}\bigr) = 0.600911986\ldots$ if $3 \nmid N$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:quasiperfect-lowerbound}, $N$ is an odd square, so $\nu_{p}(N) \geq 2$ and $p \geq 3$ for every prime $p \mid N$. Since $I(p^{a})$ is increasing in $a$, Lemma~\ref{lem:log1xx2} with $x = 1/p$ gives
\[
\log I\bigl(p^{\nu_{p}(N)}\bigr) \; \geq \; \log\Bigl(1+\frac1p+\frac1{p^{2}}\Bigr) \; > \; \frac1p .
\]
Summing over the prime divisors of $N$ and using the multiplicativity of $I$ gives $\log I(N) > \sum_{p\mid N} 1/p$, and $I(N) = 2 + 1/N$ by Proposition~\ref{prop:perfect}. For the lower bound, $\log(1+x) < x$ for $x > 0$ gives $\log B(N) = \sum_{p \mid N} \log(1 + 1/p) < \sum_{p \mid N} 1/p$. The numerical bounds follow from Theorem~\ref{thm:main}.
\end{proof}

\section{The radical of a quasiperfect number}\label{sec:radical}

Luca and Pomerance~\cite{LucaPomerance10} proved that $\operatorname{rad}(x) < 2 x^{17/26}$ for every perfect number $x$ and, assuming the $ABC$ conjecture, deduced results on the distance between perfect numbers. In this section we treat the corresponding questions for quasiperfect numbers.

\subsection*{Exponents and the radical}

\begin{lemma}\label{lem:sigma-mod8}
Let $p$ be an odd prime and let $a \geq 1$ be an integer. Then $\sigma(p^{2a}) \equiv a + 1 + a p \pmod{8}$. Consequently $\sigma(p^{2a})$ is congruent modulo $8$ to $2a+1$, $4a+1$, $6a+1$ or $1$ according as $p$ is congruent modulo $8$ to $1$, $3$, $5$ or $7$.
\end{lemma}

\begin{proof}
Since $p$ is odd, $p^{2} \equiv 1 \pmod{8}$. Among the $2a+1$ terms of $\sigma(p^{2a}) = 1 + p + \cdots + p^{2a}$, the $a+1$ even powers of $p$ are congruent to $1$ and the $a$ odd powers are congruent to $p$ modulo $8$. The second statement follows on substituting $p \equiv 1, 3, 5, 7 \pmod{8}$, the last case giving $8a + 1 \equiv 1$.
\end{proof}

\begin{theorem}\label{thm:exponents}
Let $N$ be a quasiperfect number, let $p$ be a prime factor of $N$, and write $\nu_{p}(N) = 2a$. If $p \equiv 1 \pmod{8}$, then $a \equiv 0$ or $1 \pmod{4}$. If $p \equiv 3 \pmod{8}$, then $a$ is even. If $p \equiv 5 \pmod{8}$, then $a \equiv 0$ or $3 \pmod{4}$. In particular, $p^{4} \mid N$ if $p \equiv 3 \pmod{8}$, and $p^{6} \mid N$ if $p \equiv 5 \pmod{8}$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:quasiperfect-facts}, every prime factor of $\sigma(N)$ is congruent to $1$ or $3$ modulo $8$. The set of residues $\{1, 3\}$ modulo $8$ is closed under multiplication, because $3 \cdot 3 \equiv 1 \pmod{8}$, so every positive divisor of $\sigma(N)$ is congruent to $1$ or $3$ modulo $8$. By Proposition~\ref{prop:sigma-formula}, $\sigma(p^{2a})$ divides $\sigma(N)$, hence $\sigma(p^{2a}) \equiv 1$ or $3 \pmod{8}$. By Lemma~\ref{lem:sigma-mod8}: if $p \equiv 1 \pmod{8}$, then $2a \equiv 0$ or $2 \pmod{8}$, that is, $a \equiv 0$ or $1 \pmod{4}$; if $p \equiv 3 \pmod{8}$, then $4a \equiv 0$ or $2 \pmod{8}$, and $4a \equiv 2 \pmod{8}$ is impossible, so $a$ is even; if $p \equiv 5 \pmod{8}$, then $6a \equiv 0$ or $2 \pmod{8}$, that is, $3a \equiv 0$ or $1 \pmod{4}$, so $a \equiv 0$ or $3 \pmod{4}$. Hence $a \geq 2$ in the second case and $a \geq 3$ in the third.
\end{proof}

\begin{theorem}\label{thm:radical}
Let $N$ be a quasiperfect number. Then
\begin{equation}\label{eq:radical}
\operatorname{rad}(N) \; \leq \; N^{1/2} \prod_{\substack{p \mid N \\ p \equiv 3 \, (\mathrm{mod} \, 8)}} \frac{1}{p} \prod_{\substack{p \mid N \\ p \equiv 5 \, (\mathrm{mod} \, 8)}} \frac{1}{p^{2}} \; \leq \; N^{1/2} .
\end{equation}
In particular, $\operatorname{rad}(N) \leq N^{1/2}/3$ if $3 \mid N$, and $\operatorname{rad}(N) \leq N^{1/2}/25$ if $5 \mid N$. Moreover, $\operatorname{rad}(N) = N^{1/2}$ if and only if $\nu_{p}(N) = 2$ for every prime $p \mid N$, and in that case every prime factor of $N$ is congruent to $1$ or $7$ modulo $8$ and $\gcd(15, N) = 1$.
\end{theorem}

\begin{proof}
Write $\nu_{p}(N) = 2 a_{p}$ for every prime $p \mid N$, which is possible by Proposition~\ref{prop:quasiperfect-lowerbound}. Then $N^{1/2} = \prod_{p \mid N} p^{a_{p}}$ and
\begin{equation}
\operatorname{rad}(N) \; = \; N^{1/2} \prod_{p \mid N} \frac{1}{p^{a_{p}-1}} .
\end{equation}
Every $a_{p}$ is at least $1$, and by Theorem~\ref{thm:exponents}, $a_{p} \geq 2$ if $p \equiv 3 \pmod{8}$ and $a_{p} \geq 3$ if $p \equiv 5 \pmod{8}$. This gives \eqref{eq:radical}, and the two particular cases follow from $3 \equiv 3$ and $5 \equiv 5 \pmod{8}$. Equality $\operatorname{rad}(N) = N^{1/2}$ holds if and only if $a_{p} = 1$ for every $p \mid N$; then no prime factor of $N$ is congruent to $3$ or $5$ modulo $8$, and in particular neither $3$ nor $5$ divides $N$.
\end{proof}

\begin{proposition}\label{prop:qp-gap}
If $x > y$ are quasiperfect numbers, then $x - y \geq 4 y^{1/2} + 4 > 4 \cdot 10^{35/2}$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:quasiperfect-lowerbound}, $x = u^{2}$ and $y = v^{2}$ with $u > v$ odd positive integers, so $u \geq v + 2$ and $x - y \geq (v+2)^{2} - v^{2} = 4v + 4$. Moreover $v = y^{1/2} > 10^{35/2}$.
\end{proof}

\subsection*{Consequences of the $ABC$ conjecture}

The \emph{$ABC$ conjecture} asserts that for every $\varepsilon > 0$ there is a constant $C_{\varepsilon}$ such that $\max \{ |a|, |b|, |c| \} \leq C_{\varepsilon} \operatorname{rad}(abc)^{1+\varepsilon}$ whenever $a$, $b$ and $c$ are coprime nonzero integers with $a + b = c$. We use the following two facts.

\begin{proposition}\label{prop:LP}
\begin{enumerate}
\item[(a)] If $x$ is a perfect number, then $\operatorname{rad}(x) < 2 x^{17/26}$~\cite{LucaPomerance10}.
\item[(b)] Assume the $ABC$ conjecture. Let $f$ be a polynomial with integer coefficients, of degree $d \geq 1$ and without repeated roots, and let $\varepsilon > 0$. Then there is a constant $c > 0$, depending on $f$ and $\varepsilon$, such that $\operatorname{rad}\bigl( f(n) \bigr) \geq c \, |n|^{d-1-\varepsilon}$ for every integer $n$ with $f(n) \neq 0$~\cite{LucaPomerance10}.
\end{enumerate}
\end{proposition}

\begin{theorem}\label{thm:abc-sigma}
Assume the $ABC$ conjecture and let $\varepsilon > 0$. Then there is a constant $c_{\varepsilon} > 0$ such that, for every quasiperfect number $N$,
\begin{equation}\label{eq:abc-sigma}
\operatorname{rad}(N) \, \operatorname{rad}\bigl( \sigma(N) \bigr) \; \geq \; c_{\varepsilon} \, N^{1-\varepsilon} \qquad \text{and} \qquad \operatorname{rad}\bigl( \sigma(N) \bigr) \; \geq \; c_{\varepsilon} \, N^{1/2-\varepsilon} .
\end{equation}
\end{theorem}

\begin{proof}
The integers $2N$, $1$ and $\sigma(N) = 2N+1$ are coprime, nonzero, and satisfy $2N + 1 = \sigma(N)$. Since $N$ is odd and coprime to $2N+1$, we have $\operatorname{rad}\bigl( 2N \cdot 1 \cdot \sigma(N) \bigr) = 2 \operatorname{rad}(N) \operatorname{rad}\bigl( \sigma(N) \bigr)$, and the $ABC$ conjecture gives
\begin{equation}
N \; < \; 2N + 1 \; \leq \; C_{\varepsilon} \Bigl( 2 \operatorname{rad}(N) \operatorname{rad}\bigl( \sigma(N) \bigr) \Bigr)^{1+\varepsilon} .
\end{equation}
Hence $\operatorname{rad}(N) \operatorname{rad}\bigl( \sigma(N) \bigr) > \tfrac{1}{2} C_{\varepsilon}^{-1/(1+\varepsilon)} N^{1/(1+\varepsilon)}$, and $N^{1/(1+\varepsilon)} \geq N^{1-\varepsilon}$ because $1/(1+\varepsilon) \geq 1 - \varepsilon$ and $N \geq 1$. This gives the first inequality of \eqref{eq:abc-sigma} with $c_{\varepsilon} = \tfrac{1}{2} C_{\varepsilon}^{-1/(1+\varepsilon)}$, and the second follows from $\operatorname{rad}(N) \leq N^{1/2}$, which is Theorem~\ref{thm:radical}.
\end{proof}

\begin{theorem}\label{thm:abc-even}
Assume the $ABC$ conjecture and let $k$ be an integer. Then the equation $x - y = k$ has only finitely many solutions with $x$ an even perfect number and $y$ a quasiperfect number.
\end{theorem}

\begin{proof}
Since $x$ is even and $y$ is odd, there is no solution with $k = 0$, so let $k \neq 0$. Write $x = 2^{\ell-1}(2^{\ell}-1)$ with $\ell$ prime~\cite{Dick19}, and $\ell = a + 2t$ with $a \in \{0, 1\}$ and $t \geq 0$ an integer. Put $m = 2^{t}$. Then $2x = 2^{2\ell} - 2^{\ell} = 2^{2a} m^{4} - 2^{a} m^{2}$, so $2y = g_{a}(m)$, where
\begin{equation}
g_{a}(X) \; = \; 2^{2a} X^{4} - 2^{a} X^{2} - 2k .
\end{equation}
The polynomial $g_{a}$ has integer coefficients and no repeated root: its derivative is $2^{a+1} X \bigl( 2^{a+1} X^{2} - 1 \bigr)$, and $g_{a}(0) = -2k \neq 0$, while for $z^{2} = 2^{-a-1}$ we have $g_{a}(z) = \tfrac{1}{4} - \tfrac{1}{2} - 2k = -\tfrac{1}{4} - 2k \neq 0$. By Proposition~\ref{prop:LP}(b) with $d = 4$ and $\varepsilon = 1/2$, applied to $g_{0}$ and $g_{1}$, there is a constant $c > 0$, depending only on $k$, such that $\operatorname{rad}(2y) \geq c \, m^{5/2}$. Since $y$ is odd, $\operatorname{rad}(2y) = 2 \operatorname{rad}(y)$, and since $x < 2^{2\ell-1} \leq 2 m^{4}$, we obtain $\operatorname{rad}(y) \geq \tfrac{c}{2} (x/2)^{5/8}$. On the other hand, $\operatorname{rad}(y) \leq y^{1/2}$ by Theorem~\ref{thm:radical}, and $y = x - k \leq 2x$ if $x \geq |k|$. Hence, if $x \geq |k|$, then $\tfrac{c}{2} (x/2)^{5/8} \leq (2x)^{1/2}$, which bounds $x^{1/8}$. Therefore $x$ is bounded, and $y = x - k$ is determined by $x$.
\end{proof}

\begin{theorem}\label{thm:abc-three}
Assume the $ABC$ conjecture. Let $b_{1} < b_{2} < \cdots$ be the increasing sequence of the positive integers that are perfect or quasiperfect, and let $k$ be a positive integer. Then the inequality $b_{n+2} - b_{n} \leq k$ has only finitely many solutions $n$.
\end{theorem}

\begin{proof}
Suppose that $b_{n+1} = b_{n} + k_{1}$ and $b_{n+2} = b_{n} + k_{2}$ with $1 \leq k_{1} < k_{2} \leq k$, and put $x = b_{n}$. The polynomial $f(X) = X (X + k_{1})(X + k_{2})$ has no repeated root, and there are finitely many pairs $(k_{1}, k_{2})$, so, by Proposition~\ref{prop:LP}(b) with $d = 3$ and $\varepsilon = 1/27$, there is a constant $c > 0$, depending only on $k$, such that $\operatorname{rad}\bigl( b_{n} b_{n+1} b_{n+2} \bigr) \geq c \, x^{2 - 1/27}$. On the other hand, each of $b_{n}$, $b_{n+1}$, $b_{n+2}$ is a perfect number or a quasiperfect number $b$, and $\operatorname{rad}(b) < 2 b^{17/26}$ in both cases, by Proposition~\ref{prop:LP}(a) and by Theorem~\ref{thm:radical}, since $b^{1/2} \leq b^{17/26}$. If $x \geq k$, then each of the three numbers is at most $2x$, so
\begin{equation}
\operatorname{rad}\bigl( b_{n} b_{n+1} b_{n+2} \bigr) \; \leq \; \operatorname{rad}(b_{n}) \operatorname{rad}(b_{n+1}) \operatorname{rad}(b_{n+2}) \; < \; 8 \, (2x)^{51/26} .
\end{equation}
Hence $c \, x^{53/27} < 8 \, (2x)^{51/26}$, and since $53/27 > 51/26$, because $53 \cdot 26 = 1378 > 1377 = 51 \cdot 27$, this bounds $x$.
\end{proof}

\section{Shifted abundancy indices}\label{sh:sec:intro}

We now study the two natural perturbations of $I$ obtained by shifting each divisor by one unit in the denominator.

\begin{definition}
For a positive integer $n$, the \emph{upward} and \emph{downward shifted abundancy indices} of $n$ are
\begin{equation}
I^{+}(n) = 1 + \sum_{\substack{d \mid n \\ d > 1}} \frac{1}{d+1}, \qquad I^{-}(n) = 1 + \sum_{\substack{d \mid n \\ d > 1}} \frac{1}{d-1}.
\end{equation}
\end{definition}

In both definitions the divisor $d = 1$ is deliberately left unshifted. This is not a cosmetic convention: it normalizes both functions so that $I^{+}(1) = I(1) = I^{-}(1) = 1$, it keeps $I^{-}$ finite, and, as Remark \ref{sh:rem:unshifted} explains, it supplies the single positive term that makes the entire theory possible. Since $1/(d+1) < 1/d < 1/(d-1)$ for every $d > 1$, we have the elementary chain
\begin{equation}\label{sh:eq:chain}
I^{+}(n) \; < \; I(n) \; < \; I^{-}(n) \qquad (n > 1),
\end{equation}
and the object of the remaining sections is to determine exactly how far apart these quantities can be when $n$ is odd.

Unlike $I$, neither shift is multiplicative: for instance $I^{+}(15) = 71/48$ while $I^{+}(3) \, I^{+}(5) = (5/4)(7/6) = 35/24 = 70/48$, and $I^{-}(15) = 51/28$ while $I^{-}(3) \, I^{-}(5) = (3/2)(5/4) = 15/8$. This failure of multiplicativity is exactly what makes the comparison of the shifts with $I$ a genuinely extremal problem rather than a local computation at prime powers, and it is the reason why the classical Euler-product machinery is unavailable here.

\subsection*{Motivation}

There are three reasons for studying these two functions in connection with odd perfect numbers. Write $\sigma_{-k}(n) = \sum_{d \mid n} d^{-k} = \sigma_{k}(n)/n^{k}$ for $k \geq 1$, so that $\sigma_{-1} = I$.

First, $I^{-}$ and $I^{+}$ collect all the higher abundancy indices $\sigma_{-k}(n)$ into single quantities, of which $I$ is the leading term.

\begin{proposition}\label{sh:prop:series}
For every positive integer $n$,
\begin{equation}\label{sh:eq:series}
I^{-}(n) \; = \; 1 + \sum_{k \geq 1} \bigl( \sigma_{-k}(n) - 1 \bigr) , \qquad I^{+}(n) \; = \; 1 + \sum_{k \geq 1} (-1)^{k+1} \bigl( \sigma_{-k}(n) - 1 \bigr) ,
\end{equation}
both series converging absolutely. Consequently
\begin{equation}\label{sh:eq:series-diff}
I^{-}(n) - I(n) \; = \; \sum_{k \geq 2} \bigl( \sigma_{-k}(n) - 1 \bigr) , \qquad I^{-}(n) - I^{+}(n) \; = \; 2 \sum_{j \geq 1} \bigl( \sigma_{-2j}(n) - 1 \bigr) .
\end{equation}
\end{proposition}

\begin{proof}
For every integer $d \geq 2$ the geometric series give $1/(d-1) = \sum_{k \geq 1} d^{-k}$ and $1/(d+1) = \sum_{k \geq 1} (-1)^{k+1} d^{-k}$, both absolutely convergent. Summing over the finitely many divisors $d > 1$ of $n$ and using $\sigma_{-k}(n) - 1 = \sum_{d \mid n, \, d > 1} d^{-k}$ gives \eqref{sh:eq:series}. The first identity of \eqref{sh:eq:series-diff} follows on removing the term $k = 1$, and the second on subtracting the two series of \eqref{sh:eq:series}.
\end{proof}

For a perfect number the defining equation fixes the first term, $\sigma_{-1}(N) = 2$, and says nothing directly about the others. By \eqref{sh:eq:series-diff}, the bounds for $I^{-}(N)$ and for $I^{-}(N) - I^{+}(N)$ are bounds for the totals of the remaining terms: for an odd perfect number $N$, Corollaries~\ref{sh:cor:opn} and~\ref{sh:cor:mainopn} below give
\begin{equation}
\sum_{k \geq 2} \bigl( \sigma_{-k}(N) - 1 \bigr) \; \leq \; 2 S_{\mathcal{E}} - 2 \; = \; \frac{2179}{8008} \; = \; 0.2721\ldots , \qquad \sum_{j \geq 1} \bigl( \sigma_{-2j}(N) - 1 \bigr) \; < \; 0.2124620116 .
\end{equation}

Second, the two shifts place $2$ strictly inside an interval attached to $N$: by \eqref{sh:eq:chain}, every perfect number satisfies $I^{+}(N) < 2 < I^{-}(N)$. The sharp constants determined below turn this into explicit necessary conditions that can be tested on any odd integer of Euler form without knowing whether it is perfect (Corollary~\ref{sh:cor:opn}).

Third, the quantities $I(n)$, $n/\varphi(n)$, $B(n)$ and $C(n)$ studied in the first part of this paper are multiplicative, so each is determined by the prime powers dividing $n$ taken one at a time, and any relation among them splits into independent local relations. The shifted indices are not multiplicative: by Lemma~\ref{sh:lem:gap} below, $I^{-}(n) - I^{+}(n) = \sum_{d \mid n, \, d > 1} 2/(d^{2}-1)$ is a sum over all divisors of $n$, composite ones included, measured against the total $\sum_{d \geq 3, \, d \text{ odd}} 2/(d^{2}-1) = 1/2$ taken over all odd integers. They therefore record how the divisors of $n$ are distributed among the odd integers, which is information that the multiplicative quantities do not carry, and Proposition~\ref{sh:prop:gapC} relates the two kinds of information. Whether constraints of this non-multiplicative kind can be combined with the known arithmetic conditions on an odd perfect number to exclude its existence is an open question, and it is the question that motivates the determination of the sharp constants in the following sections.

For every integer $n > 1$ we have
\begin{equation}\label{sh:eq:mainsep}
I^{-}(n) \; > \; I^{+}(n) ,
\end{equation}
by Proposition \ref{sh:prop:sep} below. The first result bounds the size of this separation on the class of integers singled out by Euler's structure theorem and Nielsen's bound.

\begin{theorem}\label{sh:thm:main}
Let $n$ be an odd integer having at least ten distinct prime divisors, exactly one prime power in its factorization carrying an odd exponent and all the others carrying even exponents. Then, writing $t_{\mathcal{E}} = \log_{2}(836970/680449)$,
\begin{equation}\label{sh:eq:mainsharp}
0 \; < \; I^{-}(n) - I^{+}(n) \; < \; \frac{1}{2}, \qquad 1 \; < \; \frac{I^{-}(n)}{I^{+}(n)} \; < \; 2^{t_{\mathcal{E}}} = \frac{836970}{680449},
\end{equation}
and both constants in \eqref{sh:eq:mainsharp} are optimal for the class in question, being approached but not attained.
\end{theorem}

\begin{remark}\label{sh:rem:mainhyp}
We say at once, so that the reader is not misled about the strength of \eqref{sh:eq:mainsep}, that the hypotheses play no role in it: the strict inequality $I^{-}(n) > I^{+}(n)$ holds for every integer $n > 1$ whatsoever, odd or even, with any number of prime divisors and any exponent pattern, and its proof is a one-line termwise comparison, since $1/(d-1) > 1/(d+1)$ for every divisor $d > 1$. What the hypotheses do control is the second half of Theorem \ref{sh:thm:main}, that is, how large the gap can be. Even there the accounting is uneven: the additive constant $1/2$ needs oddness but nothing else, being sharp already for all odd $n$, whereas the multiplicative constant $836970/680449$ genuinely uses the exponent structure, being strictly smaller than the constant $612/497$ valid for all odd integers. Determining constants of this kind is the substance of these sections, and Corollary \ref{sh:cor:mainopn} records what they give in the case of principal interest.
\end{remark}

\begin{corollary}\label{sh:cor:mainopn}
Let $n$ be an odd perfect number, so that in particular $n$ satisfies the hypotheses of Theorem \ref{sh:thm:main}. Then $I^{+}(n) < 2 < I^{-}(n)$ and
\begin{equation}
0 \; < \; I^{-}(n) - I^{+}(n) \; < \; 2 S_{\mathcal{E}} - \frac{2}{R_{\mathcal{E}}} = 0.4249240231041\ldots,
\end{equation}
in the notation of \eqref{sh:eq:RE} and \eqref{sh:eq:SE} below, which improves the universal bound $1/2$ of \eqref{sh:eq:mainsharp} by just over fifteen percent.
\end{corollary}

Theorem \ref{sh:thm:main} and Corollary \ref{sh:cor:mainopn} are proved in Section \ref{sh:sec:main}. The elementary half of Theorem \ref{sh:thm:main} depends only on Section \ref{sh:sec:prelim}; the sharp constants it quotes are established in Section \ref{sh:sec:spread}, and Corollary \ref{sh:cor:mainopn} uses in addition Corollary \ref{sh:cor:opn}. We now describe those sharp comparison constants, which occupy the following sections.

\begin{theorem}\label{sh:thm:mainO}
Put
\begin{equation}\label{sh:eq:Rstar}
R^{\ast} = \frac{I(315)}{I^{+}(315)} = \frac{3254203392}{3001892677} = 1.084050544822325771642\ldots,
\end{equation}
and $c' = \log_{2} R^{\ast} = 0.1164320252014595917677\ldots$. Then for every odd positive integer $n$,
\begin{equation}
\frac{I(n)}{2^{0}} \; \geq \; I^{+}(n) \; \geq \; \frac{I(n)}{2^{c'}} .
\end{equation}
Both constants are optimal. The left-hand inequality is an equality if and only if $n = 1$, and no constant $c > 0$ is admissible there. The right-hand inequality is an equality if and only if $n = 315 = 3^{2} \cdot 5 \cdot 7$, and no constant smaller than $c'$ is admissible.
\end{theorem}

The hypothesis that $n$ be odd is essential and cannot be weakened: for $n = 12$ one computes $I(12)/I^{+}(12) = 1.164853250434\ldots > R^{\ast}$, so the right-hand inequality of Theorem \ref{sh:thm:mainO} already fails at $n = 12$ (see Remark \ref{sh:rem:even}).

The downward shift behaves analogously, but with a noticeably larger optimal constant and a different, smaller extremal integer.

\begin{theorem}\label{sh:thm:mainminusO}
Put
\begin{equation}\label{sh:eq:Sstar}
S^{\ast} = \frac{I^{-}(15)}{I(15)} = \frac{255}{224} = 1.138392857142857142857\ldots,
\end{equation}
and $c'' = \log_{2} S^{\ast} = 0.1869985148012538301362\ldots$. Then for every odd positive integer $n$,
\begin{equation}
2^{0} \, I(n) \; \leq \; I^{-}(n) \; \leq \; 2^{c''} I(n) .
\end{equation}
Both constants are optimal. The left-hand inequality is an equality if and only if $n = 1$, and no constant $c > 0$ is admissible there. The right-hand inequality is an equality if and only if $n = 15 = 3 \cdot 5$, and no constant smaller than $c''$ is admissible.
\end{theorem}

Combining Theorems \ref{sh:thm:mainO} and \ref{sh:thm:mainminusO} with \eqref{sh:eq:chain} gives, for every odd $n > 1$, the sharp chain
\begin{equation}\label{sh:eq:sandwich}
2^{-c'} I(n) \; \leq \; I^{+}(n) \; < \; I(n) \; < \; I^{-}(n) \; \leq \; 2^{c''} I(n),
\end{equation}
in which the outer constants cannot be improved. One might expect the resulting comparison of the two shifts with each other, namely $I^{-}(n) \leq 2^{c' + c''} I^{+}(n)$, to be sharp as well. It is not, and the loss is genuine rather than a rounding artifact: the two outer extremal problems are solved at different integers, $315$ and $15$, so no single $n$ can be extremal for both. The correct constant is smaller and is again attained.

\begin{theorem}\label{sh:thm:spreadO}
Put
\begin{equation}\label{sh:eq:Tstar}
T^{\ast} = \frac{I^{-}(15)}{I^{+}(15)} = \frac{612}{497} = 1.231388329979879275654\ldots,
\end{equation}
and $t = \log_{2} T^{\ast} = 0.3002858011303656023128\ldots$. Then $I^{-}(n) \leq 2^{t} \, I^{+}(n)$ for every odd $n$, with equality if and only if $n = 15$, and $t$ is optimal. Moreover
\begin{equation}
t = 0.3002858011\ldots \; < \; c' + c'' = 0.3034305400\ldots,
\end{equation}
so the sharp spread constant is strictly smaller than the sum of the two sharp one-sided constants.
\end{theorem}

Our motivation comes from the theory of odd perfect numbers. Euler proved that an odd perfect number must have exactly one prime power with an odd exponent (Proposition \ref{sh:prop:euler} below), and Nielsen \cite{Nil15} proved that such a number has at least ten distinct prime divisors, improving his own earlier bound of nine \cite{nielsen2007}; Ochem and Rao showed that any odd perfect number exceeds $10^{1500}$ \cite{Och12} and gave complementary bounds involving the total number of prime factors counted with multiplicity \cite{ochemrao2014}. These conditions single out a distinguished class of odd integers, and on that class all three extremal constants improve.

\begin{definition}\label{sh:def:euler}
An odd positive integer $n$ is said to be of \emph{Euler form} if at most one prime power in the canonical factorization of $n$ carries an odd exponent; equivalently, if $n = p^{\alpha} m^{2}$ with $p$ prime, $p \nmid m$ and $\alpha$ odd, or $n$ is a perfect square. We write $\mathcal{E}$ for the set of odd integers of Euler form, and $\mathcal{E}_{10}$ for the subset of those $n \in \mathcal{E}$ with exactly one odd exponent and $\omega(n) \geq 10$, where $\omega$ counts distinct prime divisors.
\end{definition}

\begin{theorem}\label{sh:thm:mainE}
Put
\begin{equation}\label{sh:eq:RE}
R_{\mathcal{E}} = \frac{I(2205)}{I^{+}(2205)} = \frac{29332068105860657280}{27090788267918857153} = 1.082732175076497971588\ldots,
\end{equation}
and $c'_{\mathcal{E}} = \log_{2} R_{\mathcal{E}} = 0.1146764216408366729078\ldots$. Then for every $n \in \mathcal{E}$,
\begin{equation}
\frac{I(n)}{2^{0}} \; \geq \; I^{+}(n) \; \geq \; \frac{I(n)}{2^{c'_{\mathcal{E}}}} ,
\end{equation}
and both constants are optimal on $\mathcal{E}$. The right-hand inequality is an equality if and only if $n = 2205 = 3^{2} \cdot 5 \cdot 7^{2}$. On the smaller class $\mathcal{E}_{10}$ the same two constants are optimal, but there the right-hand inequality is strict for every $n$, the value $c'_{\mathcal{E}}$ being approached and not attained.
\end{theorem}

\begin{theorem}\label{sh:thm:mainminusE}
Put
\begin{equation}\label{sh:eq:SE}
S_{\mathcal{E}} = \frac{I^{-}(45)}{I(45)} = \frac{18195}{16016} = 1.136051448551448551449\ldots, \qquad T_{\mathcal{E}} = \frac{I^{-}(45)}{I^{+}(45)} = \frac{836970}{680449} = 1.230026056324573921\ldots,
\end{equation}
and $c''_{\mathcal{E}} = \log_{2} S_{\mathcal{E}} = 0.1840281718930352745525\ldots$, $t_{\mathcal{E}} = \log_{2} T_{\mathcal{E}} = 0.2986888772979174328\ldots$. Then for every $n \in \mathcal{E}$,
\begin{equation}
2^{0} \, I(n) \; \leq \; I^{-}(n) \; \leq \; 2^{c''_{\mathcal{E}}} I(n), \qquad I^{-}(n) \; \leq \; 2^{t_{\mathcal{E}}} \, I^{+}(n),
\end{equation}
and all three constants are optimal on $\mathcal{E}$. Both right-hand inequalities are equalities if and only if $n = 45 = 3^{2} \cdot 5$. On $\mathcal{E}_{10}$ the same constants are optimal but neither is attained.
\end{theorem}

It is worth emphasizing how little the extra structural hypotheses buy: passing from all odd integers to the Euler class moves each optimal exponent only in the third decimal place, and imposing $\omega(n) \geq 10$ on top of the Euler form does not move it at all. This is a genuine phenomenon rather than a defect of the method, and Sections \ref{sh:sec:euler} and \ref{sh:sec:spread} identify exactly why: each supremum on $\mathcal{E}_{10}$ is approached along integers whose auxiliary primes tend to infinity and therefore contribute nothing in the limit.

Finally, the two-sided information about $I^{+}$ and $I^{-}$ at an odd perfect number, which feeds Corollary \ref{sh:cor:mainopn}, is the following.

\begin{corollary}\label{sh:cor:opn}
If $n$ is an odd perfect number, then
\begin{equation}
1.847178873998728783 \; < \; \frac{2}{R_{\mathcal{E}}} \; \leq \; I^{+}(n) \; < \; 2 \; < \; I^{-}(n) \; \leq \; 2 S_{\mathcal{E}} = \frac{18195}{8008} = 2.2721028971\ldots .
\end{equation}
Consequently, an odd integer $n$ of Euler form with $I^{+}(n) \leq 2/R_{\mathcal{E}}$, or with $I^{-}(n) \geq 18195/8008$, cannot be perfect.
\end{corollary}

\section{Preliminaries}\label{sh:sec:prelim}

Throughout, $p$ and $q$ denote primes, $\nu_{p}(n)$ is the exponent of $p$ in $n$, $\omega(n)$ is the number of distinct prime divisors of $n$, $\tau(n)$ is the number of divisors of $n$, $\pi(x)$ is the number of primes not exceeding $x$, and $\sigma(n) = \sum_{d \mid n} d$. Since $d \mapsto n/d$ permutes the divisors of $n$, we have $I(n) = \sigma(n)/n$, and $I$ is multiplicative with $I(p^{a}) = 1 + p^{-1} + \cdots + p^{-a}$.

\begin{definition}
For $n \geq 1$ we write
\begin{equation}
R(n) = \frac{I(n)}{I^{+}(n)}, \qquad S(n) = \frac{I^{-}(n)}{I(n)}, \qquad T(n) = \frac{I^{-}(n)}{I^{+}(n)} = R(n) \, S(n)
\end{equation}
for the three comparison ratios. By \eqref{sh:eq:chain} all three exceed $1$ for $n > 1$.
\end{definition}

\begin{proposition}\label{sh:prop:trivial}
For every $n \geq 1$ we have $I^{+}(n) \leq I(n) \leq I^{-}(n)$, with equality throughout if and only if $n = 1$. Moreover
\begin{equation}
\inf \{ R(n) : n \text{ odd} \} = \inf \{ S(n) : n \text{ odd} \} = \inf \{ T(n) : n \text{ odd} \} = 1,
\end{equation}
and none of the three infima is attained by any odd $n > 1$.
\end{proposition}

\begin{proof}
Comparing the defining sums term by term, the contributions of $d = 1$ agree and every divisor $d > 1$ contributes $1/(d+1) < 1/d < 1/(d-1)$. Hence
\begin{equation}\label{sh:eq:differences}
I(n) - I^{+}(n) = \sum_{\substack{d \mid n \\ d > 1}} \frac{1}{d(d+1)} \geq 0, \qquad I^{-}(n) - I(n) = \sum_{\substack{d \mid n \\ d > 1}} \frac{1}{d(d-1)} \geq 0,
\end{equation}
and each quantity vanishes exactly when $n$ has no divisor exceeding $1$, that is, when $n = 1$. For the infima, take $n = p$ an odd prime; then $R(p) = (1 + 1/p)/(1 + 1/(p+1))$, $S(p) = (1 + 1/(p-1))/(1 + 1/p)$ and $T(p) = (1 + 1/(p-1))/(1 + 1/(p+1))$, each of which tends to $1$ as $p \to \infty$ while remaining strictly greater than $1$.
\end{proof}

Proposition \ref{sh:prop:trivial} already settles every left-hand constant appearing in Theorems \ref{sh:thm:mainO}, \ref{sh:thm:mainminusO}, \ref{sh:thm:mainE} and \ref{sh:thm:mainminusE}: for instance $I(n)/2^{c} \geq I^{+}(n)$ holds for all odd $n$ if and only if $2^{c} \leq \inf R(n) = 1$, that is, if and only if $c \leq 0$, and identically for $S$ and $T$. So $c = 0$ is optimal on the full odd class and on every subclass considered here, since the family of primes used in the proof can be replaced by $p \cdot q_{1}^{2} \cdots q_{9}^{2}$ with all primes tending to infinity in order to stay inside $\mathcal{E}_{10}$. All the remaining work concerns the upper constants, that is, the determination of $\sup R(n)$, $\sup S(n)$ and $\sup T(n)$.

We now record Euler's classical parity restriction, which explains Definition \ref{sh:def:euler}; for its history see Dickson \cite[Ch.~I]{Dick19}.

\begin{proposition}[Euler]\label{sh:prop:euler}
Let $n$ be an odd perfect number. Then exactly one prime power in the canonical factorization of $n$ carries an odd exponent, and all the remaining exponents are even. Consequently $n \in \mathcal{E}$, and by \cite{Nil15} in fact $n \in \mathcal{E}_{10}$.
\end{proposition}

\begin{proof}
Write $n = \prod_{i=1}^{k} p_{i}^{a_{i}}$ with distinct odd primes $p_{i}$. Perfection means $\sigma(n) = 2n$, and since $n$ is odd we have $2n \equiv 2 \pmod{4}$, so $\nu_{2}(\sigma(n)) = 1$. On the other hand $\sigma$ is multiplicative, so $\sigma(n) = \prod_{i=1}^{k} \sigma(p_{i}^{a_{i}})$. For an odd prime $p$ we have $\sigma(p^{a}) = 1 + p + \cdots + p^{a} \equiv a + 1 \pmod{2}$, because each of the $a+1$ summands is odd. Hence $\sigma(p_{i}^{a_{i}})$ is even precisely when $a_{i}$ is odd. Since $\nu_{2}$ of a product is the sum of the $\nu_{2}$ of its factors and $\nu_{2}(\sigma(n)) = 1$, exactly one factor $\sigma(p_{i}^{a_{i}})$ can be even, and that factor satisfies $\nu_{2} = 1$. Therefore exactly one exponent $a_{i}$ is odd. The last assertion follows from Nielsen's theorem \cite{Nil15} that $\omega(n) \geq 10$ for every odd perfect number.
\end{proof}

Note that Definition \ref{sh:def:euler} allows $n$ to be a perfect square, that is, to have no odd exponent at all; this slightly larger class is the natural one for our extremal problem, since it is closed under the truncation operations used in Section \ref{sh:sec:reduction}, whereas the class of integers with exactly one odd exponent is not. The distinction matters, and we shall be careful with it: a perfect square lies in $\mathcal{E}$ but never in $\mathcal{E}_{10}$.

\section{Separation of the two shifts}\label{sh:sec:main}

The separation itself is elementary, and we isolate it first in the generality in which it actually holds.

\begin{proposition}\label{sh:prop:sep}
For every integer $n > 1$ we have $I^{-}(n) > I^{+}(n)$, and $I^{-}(1) = I^{+}(1) = 1$. For odd $n$ this is the outer pair of the chain \eqref{sh:eq:chain}, but the statement needs neither oddness nor that chain, so we prove it directly.
\end{proposition}

\begin{proof}
Both quantities are $1$ plus a sum indexed by the divisors $d > 1$ of $n$, the summands being $1/(d-1)$ and $1/(d+1)$ respectively. For every such $d$ we have $d + 1 > d - 1 \geq 1 > 0$, hence $1/(d-1) > 1/(d+1)$. Summing over the divisors $d > 1$ of $n$, of which there is at least one because $n > 1$, gives $I^{-}(n) - I^{+}(n) = \sum_{d \mid n, \, d > 1} \bigl( 1/(d-1) - 1/(d+1) \bigr) > 0$. For $n = 1$ the index set is empty and both sums vanish.
\end{proof}

The size of the gap is governed by a telescoping estimate, which is where oddness enters.

\begin{lemma}\label{sh:lem:gap}
For every $n \geq 1$,
\begin{equation}\label{sh:eq:gapsum}
I^{-}(n) - I^{+}(n) = \sum_{\substack{d \mid n \\ d > 1}} \frac{2}{d^{2}-1} .
\end{equation}
If $n$ is odd then $I^{-}(n) - I^{+}(n) < 1/2$, and if in addition $n$ is divisible by every odd integer in $[3,k]$ for some odd $k \geq 3$, then
\begin{equation}\label{sh:eq:gaprate}
\frac{1}{2} - \frac{1}{k+1} \; \leq \; I^{-}(n) - I^{+}(n) \; < \; \frac{1}{2} .
\end{equation}
For general $n$ the corresponding bound is $I^{-}(n) - I^{+}(n) < 3/2$, and both $1/2$ and $3/2$ are optimal, being approached along $m_{k}$ and along $\operatorname{lcm}(1,\ldots,k)$ respectively as $k \to \infty$, where $m_{k}$ denotes the odd part of $\operatorname{lcm}(1,\ldots,k)$.
\end{lemma}

\begin{proof}
For every integer $d > 1$ we have $1/(d-1) - 1/(d+1) = 2/\bigl( (d-1)(d+1) \bigr) = 2/(d^{2}-1)$, which gives \eqref{sh:eq:gapsum}. If $n$ is odd then its divisors $d > 1$ are distinct odd integers at least $3$, so \eqref{sh:eq:gapsum} is a subsum of
\begin{equation}\label{sh:eq:telescope}
\sum_{\substack{d \geq 3 \\ d \text{ odd}}} \frac{2}{d^{2}-1} = \sum_{j \geq 1} \Bigl( \frac{1}{2j} - \frac{1}{2j+2} \Bigr) = \frac{1}{2},
\end{equation}
the series \eqref{sh:eq:telescope} telescoping because consecutive odd integers $d = 2j+1$ produce the consecutive even reciprocals $1/(2j)$ and $1/(2j+2)$. The subsum is proper, because no integer is divisible by every odd integer exceeding $1$, so the inequality is strict. If every odd $d \in [3,k]$ divides $n$, the same telescoping gives the partial sum
\begin{equation}
\sum_{\substack{3 \leq d \leq k \\ d \text{ odd}}} \frac{2}{d^{2}-1} = \frac{1}{2} - \frac{1}{k+1},
\end{equation}
which is a lower bound for \eqref{sh:eq:gapsum}, proving \eqref{sh:eq:gaprate}. For general $n$ the divisors $d > 1$ are distinct integers at least $2$, and substituting $j = d-1$ gives
\begin{equation}\label{sh:eq:telescope2}
\sum_{d \geq 2} \frac{2}{d^{2}-1} = \sum_{j \geq 1} \Bigl( \frac{1}{j} - \frac{1}{j+2} \Bigr) = 1 + \frac{1}{2} = \frac{3}{2},
\end{equation}
the telescoping now proceeding in steps of two so that the first two terms survive; the same properness argument gives strict inequality. For the optimality of the two constants, every odd $d \leq k$ divides $m_{k}$ and every $d \leq k$ divides $\operatorname{lcm}(1,\ldots,k)$, so the corresponding partial sums of \eqref{sh:eq:telescope} and \eqref{sh:eq:telescope2} are attained, and they converge to $1/2$ and $3/2$.
\end{proof}

\begin{proposition}\label{sh:prop:gapC}
For every integer $n > 1$,
\begin{equation}\label{sh:eq:gapC}
I^{-}(n) - I^{+}(n) \; \geq \; 2 \sum_{p \mid n} \frac{1}{p^{2}-1} \; > \; \sum_{p \mid n} \frac{1}{p^{2}-1} \; > \; \log C(n) ,
\end{equation}
where $C(n) = \prod_{p \mid n} p^{2}/(p^{2}-1)$ as in \eqref{eq:Phidef}. Consequently $I^{-}(n) - I^{+}(n) > 2 \log C(n)$ and
\begin{equation}\label{sh:eq:gapB}
B(n) \; > \; \frac{n}{\varphi(n)} \exp\Bigl( - \frac{I^{-}(n) - I^{+}(n)}{2} \Bigr) .
\end{equation}
\end{proposition}

\begin{proof}
The prime divisors of $n$ are among the divisors $d > 1$ of $n$, and every term of \eqref{sh:eq:gapsum} is positive, which gives the first inequality; the second holds because the sum is positive. Since $\log(1+x) < x$ for $x > 0$,
\begin{equation}
\log C(n) \; = \; \sum_{p \mid n} \log\Bigl( 1 + \frac{1}{p^{2}-1} \Bigr) \; < \; \sum_{p \mid n} \frac{1}{p^{2}-1} ,
\end{equation}
which gives the third inequality and $I^{-}(n) - I^{+}(n) > 2 \log C(n)$. By Lemma~\ref{lem:identities}, $C(n) = \Phi(n)/B(n)$ with $\Phi(n) = n/\varphi(n)$, and \eqref{sh:eq:gapB} follows.
\end{proof}

\begin{lemma}\label{sh:lem:gapsharp}
The constant $1/2$ in \eqref{sh:eq:gaprate} is optimal even for the class $\mathcal{E}_{10}$: there exist $n \in \mathcal{E}_{10}$ with $I^{-}(n) - I^{+}(n)$ arbitrarily close to $1/2$.
\end{lemma}

\begin{proof}
Let $k \geq 29$ be odd, let $m_{k}$ denote the odd part of $\operatorname{lcm}(1,2,\ldots,k)$, so that every odd $d \leq k$ divides $m_{k}$ and $\omega(m_{k}) = \pi(k) - 1$, and let $q$ be any prime exceeding $k$, necessarily odd since $q > k \geq 29$. Put
\begin{equation}
n_{k} = m_{k}^{2} \, q .
\end{equation}
Both $m_{k}$ and $q$ are odd, so $n_{k}$ is odd. Every exponent of $m_{k}^{2}$ is even and $q \nmid m_{k}$, since every prime factor of $m_{k}$ is at most $k < q$, so $n_{k}$ has exactly one prime power with an odd exponent, namely $q^{1}$; and $\omega(n_{k}) = \omega(m_{k}) + 1 = \pi(k) \geq \pi(29) = 10$. Hence $n_{k} \in \mathcal{E}_{10}$. Since $m_{k} \mid n_{k}$, every odd $d \in [3,k]$ divides $n_{k}$, so \eqref{sh:eq:gaprate} gives $1/2 - 1/(k+1) \leq I^{-}(n_{k}) - I^{+}(n_{k}) < 1/2$, and letting $k \to \infty$ through odd values completes the proof.
\end{proof}

\begin{remark}\label{sh:rem:square}
The auxiliary prime $q$ in Lemma \ref{sh:lem:gapsharp} is not a convenience but a necessity. The integer $m_{k}^{2}$ alone is a perfect square, hence has \emph{no} prime power with an odd exponent; it therefore lies in $\mathcal{E}$ but not in $\mathcal{E}_{10}$, and cannot be used to test optimality on the class of Theorem \ref{sh:thm:main}. Multiplying by a single new prime restores the required parity without disturbing any of the divisors already present, since $m_{k} \mid m_{k}^{2} q$.
\end{remark}

\begin{proof}[Proof of Theorem \ref{sh:thm:main}]
Let $n$ satisfy the hypotheses. Having at least ten distinct prime divisors, $n$ exceeds $1$, so \eqref{sh:eq:mainsep} is Proposition \ref{sh:prop:sep}, and the two left-hand strict inequalities in \eqref{sh:eq:mainsharp} follow as well.

The additive upper bound $I^{-}(n) - I^{+}(n) < 1/2$ is Lemma \ref{sh:lem:gap}, $n$ being odd, and its optimality on the class in question is Lemma \ref{sh:lem:gapsharp}, whose construction is not negotiable for the reason given in Remark \ref{sh:rem:square}.

For the multiplicative bound, the hypotheses place $n$ in $\mathcal{E}_{10} \subseteq \mathcal{E}$, so Theorem \ref{sh:thm:mainminusE} gives $I^{-}(n) \leq 2^{t_{\mathcal{E}}} I^{+}(n)$ with $2^{t_{\mathcal{E}}} = T_{\mathcal{E}} = 836970/680449$, the inequality being strict on $\mathcal{E}_{10}$ because equality on $\mathcal{E}$ occurs only at $n = 45$, which has $\omega(45) = 2 < 10$. The same theorem shows that $T_{\mathcal{E}}$ is approached along $45 \cdot q_{1}^{2} \cdots q_{8}^{2}$ with the primes $q_{i}$ tending to infinity, all of which lie in $\mathcal{E}_{10}$, so no smaller constant is admissible.
\end{proof}

\begin{remark}
The proof shows exactly where each hypothesis is used. Oddness and the size of $\omega(n)$ are irrelevant to \eqref{sh:eq:mainsep}, which needs only $n > 1$; the additive bound $1/2$ needs oddness but nothing else, since for even $n$ the sharp constant is $3/2$ by Lemma \ref{sh:lem:gap}; and only the multiplicative bound uses the Euler form, and even there the hypothesis $\omega(n) \geq 10$ affects nothing but attainment. This is the honest accounting behind Remark \ref{sh:rem:mainhyp}.
\end{remark}

\begin{proof}[Proof of Corollary \ref{sh:cor:mainopn}]
Let $n$ be an odd perfect number. By Proposition \ref{sh:prop:euler} and Nielsen's theorem \cite{Nil15}, $n$ satisfies the hypotheses of Theorem \ref{sh:thm:main}, so $I^{-}(n) - I^{+}(n) > 0$. By Corollary \ref{sh:cor:opn} we have $2/R_{\mathcal{E}} \leq I^{+}(n) < 2 < I^{-}(n) \leq 2 S_{\mathcal{E}}$, and subtracting the extreme bounds gives
\begin{equation}
I^{-}(n) - I^{+}(n) \; < \; 2 S_{\mathcal{E}} - \frac{2}{R_{\mathcal{E}}} = \frac{18195}{8008} - \frac{27090788267918857153}{14666034052930328640} = \frac{43623651349277204129}{102662238370512300480},
\end{equation}
whose decimal expansion begins $0.4249240231041\ldots$, smaller than $1/2$ by just over fifteen percent.
\end{proof}

\section{A divisor-local decomposition}\label{sh:sec:decomp}

The whole analysis of the sharp constants rests on the observation that the quantity whose sign we must control is itself a divisor sum, with a weight depending only on the divisor and on the constant being tested.

\begin{definition}\label{sh:def:g}
For a real number $c > 1$ define $g_{c} : \mathbb{Z}_{\geq 1} \to \mathbb{R}$ by
\begin{equation}
g_{c}(1) = c - 1, \qquad g_{c}(d) = \frac{c}{d+1} - \frac{1}{d} \quad (d > 1),
\end{equation}
and for $n \geq 1$ set $G_{c}(n) = \sum_{d \mid n} g_{c}(d)$.
\end{definition}

\begin{lemma}\label{sh:lem:decomp}
For every $c > 1$ and every $n \geq 1$ we have
\begin{equation}
G_{c}(n) = c \, I^{+}(n) - I(n) .
\end{equation}
In particular $I^{+}(n) \geq I(n)/c$ holds if and only if $G_{c}(n) \geq 0$; equivalently, $G_{c}(n) \geq 0$ if and only if $c \geq R(n)$.
\end{lemma}

\begin{proof}
By the definitions,
\begin{equation}
c \, I^{+}(n) - I(n) = c \Bigl( 1 + \sum_{d \mid n,\, d>1} \frac{1}{d+1} \Bigr) - \Bigl( 1 + \sum_{d \mid n,\, d>1} \frac{1}{d} \Bigr) = (c-1) + \sum_{d \mid n,\, d>1} \Bigl( \frac{c}{d+1} - \frac{1}{d} \Bigr),
\end{equation}
which is exactly $G_{c}(n)$. Since $I^{+}(n) > 0$, dividing by $I^{+}(n)$ gives the stated equivalences.
\end{proof}

\begin{lemma}\label{sh:lem:sign}
Let $c > 1$ and let $d > 1$ be an integer. Then $g_{c}(d) > 0$ if and only if $d > 1/(c-1)$. In particular, if $c > 14/13$ then $g_{c}(d) > 0$ for every integer $d \geq 13$.
\end{lemma}

\begin{proof}
For $d > 1$ we have $g_{c}(d) = \bigl( cd - (d+1) \bigr) / \bigl( d(d+1) \bigr)$, whose denominator is positive; the numerator equals $d(c-1) - 1$, which is positive, zero or negative according as $d$ is greater than, equal to or less than $1/(c-1)$. If $c > 14/13$ then $1/(c-1) < 13$, so every integer $d \geq 13$ satisfies $d > 1/(c-1)$.
\end{proof}

We record the two companion decompositions now, since they are proved by the identical computation and will be used in Sections \ref{sh:sec:minus} and \ref{sh:sec:spread}.

\begin{definition}\label{sh:def:hk}
For a real number $c > 1$ define $h_{c}, k_{c} : \mathbb{Z}_{\geq 1} \to \mathbb{R}$ by
\begin{equation}
h_{c}(1) = k_{c}(1) = c-1, \qquad h_{c}(d) = \frac{c}{d} - \frac{1}{d-1}, \qquad k_{c}(d) = \frac{c}{d+1} - \frac{1}{d-1} \quad (d > 1),
\end{equation}
and set $H_{c}(n) = \sum_{d \mid n} h_{c}(d)$ and $K_{c}(n) = \sum_{d \mid n} k_{c}(d)$.
\end{definition}

\begin{lemma}\label{sh:lem:decomp2}
For every $c > 1$ and every $n \geq 1$ we have $H_{c}(n) = c \, I(n) - I^{-}(n)$ and $K_{c}(n) = c \, I^{+}(n) - I^{-}(n)$. Consequently $H_{c}(n) \geq 0$ if and only if $c \geq S(n)$, and $K_{c}(n) \geq 0$ if and only if $c \geq T(n)$. Moreover, for $d > 1$,
\begin{equation}
h_{c}(d) > 0 \iff d > \frac{c}{c-1}, \qquad k_{c}(d) > 0 \iff d > \frac{c+1}{c-1} .
\end{equation}
In particular, if $c > 9/8$ then $h_{c}(d) > 0$ for every integer $d \geq 9$, and if $c > 6/5$ then $k_{c}(d) > 0$ for every integer $d \geq 11$.
\end{lemma}

\begin{proof}
The two identities follow exactly as in Lemma \ref{sh:lem:decomp}, the $d=1$ terms of $I$, $I^{+}$ and $I^{-}$ all being equal to $1$. For the sign conditions, $h_{c}(d) = \bigl( c(d-1) - d \bigr) / \bigl( d(d-1) \bigr) = \bigl( d(c-1) - c \bigr)/\bigl( d(d-1) \bigr)$ has positive denominator for $d > 1$, so its sign is that of $d(c-1) - c$; similarly $k_{c}(d) = \bigl( c(d-1) - (d+1) \bigr) / \bigl( (d+1)(d-1) \bigr)$ has the sign of $d(c-1) - (c+1)$. Finally $c > 9/8$ gives $c/(c-1) < 9$ and $c > 6/5$ gives $(c+1)/(c-1) < 11$.
\end{proof}

The three thresholds $14/13$, $9/8$ and $6/5$ govern the three problems, and they are what make the deficit sets finite: for admissible $c$ only the odd divisors $d \in \{3,5,7,9,11\}$, respectively $d \in \{3,5,7\}$ and $d \in \{3,5,7,9\}$, can contribute negatively.

\begin{remark}\label{sh:rem:unshifted}
Leaving $d = 1$ unshifted is essential. If one were to define $\widetilde{I}(n) = \sum_{d \mid n} 1/(d+1)$, shifting every divisor including $d=1$, then the surplus term $c-1$ would disappear from $G_{c}$, no positive contribution would remain to offset the deficits at $d \in \{3,5,7,9,11\}$, and no constant $c$ of the sort considered here would exist; indeed $I(n)/\widetilde{I}(n) \to 2$ as $n$ runs through the primes. For the downward shift the point is even more basic: shifting $d = 1$ as well would make the term $1/(d-1)$ undefined.
\end{remark}

\section{Reduction and truncation}\label{sh:sec:reduction}

All three extremal problems are governed by a weight function that is positive beyond an explicit threshold, so we prove the reduction machinery once, in that generality, and then specialize. Throughout this section $D$ denotes an integer with $D \geq 3$, and $w : \mathbb{Z}_{\geq 1} \to \mathbb{R}$ is any function satisfying
\begin{equation}\label{sh:eq:posbeyond}
w(d) > 0 \qquad \text{for every integer } d \geq D .
\end{equation}
We write $W(n) = \sum_{d \mid n} w(d)$, and we let $\Pi_{D}$ denote the set of odd primes below $D$. By Lemma \ref{sh:lem:sign} the weight $g_{c}$ of Definition \ref{sh:def:g} satisfies \eqref{sh:eq:posbeyond} with $D = 13$ whenever $c > 14/13$, and by Lemma \ref{sh:lem:decomp2} the weights $h_{c}$ and $k_{c}$ satisfy it with $D = 9$ whenever $c > 9/8$, respectively $D = 11$ whenever $c > 6/5$.

\begin{lemma}[Reduction]\label{sh:lem:reduction}
Let $w$ and $D$ be as above, let $n$ be odd, and set $m = \prod_{p \in \Pi_{D}} p^{\nu_{p}(n)}$. Then $W(n) \geq W(m)$, with equality if and only if $n = m$. Moreover $m$ has the same exponent parities as $n$ at every prime below $D$, and no other prime divides $m$.
\end{lemma}

\begin{proof}
By construction $m \mid n$, so every divisor of $m$ is a divisor of $n$ and $W(n) - W(m) = \sum_{d \mid n, \, d \nmid m} w(d)$. Let $d \mid n$ with $d \nmid m$. Since $m$ contains the full $p$-part of $n$ for every odd prime $p < D$, the divisor $d$ must be divisible by some prime $q \mid n$ with $q \notin \Pi_{D}$. As $n$ is odd, $q$ is odd, so $q$ is an odd prime that is not smaller than $D$, whence $d \geq q \geq D$. By \eqref{sh:eq:posbeyond} each such term is positive. The displayed sum is therefore positive unless it is empty, and it is empty exactly when every divisor of $n$ divides $m$, that is, when $n = m$. The remaining assertions are immediate from the definition of $m$.
\end{proof}

\begin{lemma}[Truncation]\label{sh:lem:trunc}
Let $w$ and $D$ be as above and let $m$ be odd.
\begin{enumerate}
\item[(i)] If $p$ is a prime with $a = \nu_{p}(m) \geq 1$ and $p^{a} \geq D$, then $W(m) > W(m/p)$.
\item[(ii)] If $p$ is a prime with $a = \nu_{p}(m) \geq 2$ and $p^{a-1} \geq D$, then $W(m) > W(m/p^{2})$, and $m/p^{2}$ has the same exponent parities as $m$ at every prime.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), the divisors of $m$ that do not divide $m/p$ are exactly those $d \mid m$ with $\nu_{p}(d) = a$; each such $d$ is divisible by $p^{a}$ and hence satisfies $d \geq p^{a} \geq D$, so $w(d) > 0$ by \eqref{sh:eq:posbeyond}. There is at least one such divisor, namely $d = p^{a}$, so $W(m) - W(m/p) = \sum_{\nu_{p}(d) = a} w(d) > 0$. For (ii), the divisors of $m$ that do not divide $m/p^{2}$ are those with $\nu_{p}(d) \in \{a-1, a\}$, each of which is at least $p^{a-1} \geq D$; the same argument applies, and dividing by $p^{2}$ changes no exponent parity.
\end{proof}

\begin{corollary}\label{sh:cor:lists}
Let $w$ and $D$ be as above. For a prime $p$ put $\alpha_{p} = \max \{ a \geq 0 : p^{a} < D \}$ and $\beta_{p} = 1 + \alpha_{p}$. Then
\begin{align}
\inf \{ W(n) : n \text{ odd} \} &= \min \Bigl\{ W(m) : m = \textstyle\prod_{p \in \Pi_{D}} p^{e_{p}}, \; 0 \leq e_{p} \leq \alpha_{p} \Bigr\}, \\
\inf \{ W(n) : n \in \mathcal{E} \} &= \min \Bigl\{ W(m) : m = \textstyle\prod_{p \in \Pi_{D}} p^{e_{p}}, \; 0 \leq e_{p} \leq \beta_{p}, \; \#\{ p : e_{p} \text{ odd} \} \leq 1 \Bigr\},
\end{align}
and in both cases the minimum is attained on the indicated finite list.
\end{corollary}

\begin{proof}
Given an odd $n$, Lemma \ref{sh:lem:reduction} replaces $n$ by $m$ supported on $\Pi_{D}$ without increasing $W$. For the first identity apply Lemma \ref{sh:lem:trunc}(i) repeatedly: whenever some $e_{p} = \nu_{p}(m)$ satisfies $p^{e_{p}} \geq D$, that is, whenever $e_{p} > \alpha_{p}$, divide by $p$. Each step strictly decreases $W$ and strictly decreases $m$, so the process terminates at a member of the first list. For the second identity note that $m \in \mathcal{E}$ whenever $n \in \mathcal{E}$, by the parity clause of Lemma \ref{sh:lem:reduction}, and apply Lemma \ref{sh:lem:trunc}(ii), which preserves all exponent parities and hence membership in $\mathcal{E}$: whenever $e_{p} \geq 2$ and $p^{e_{p}-1} \geq D$, that is, whenever $e_{p} > \beta_{p}$, divide by $p^{2}$. Since the lists consist of odd integers, and of members of $\mathcal{E}$ in the second case, the reverse inequalities are trivial, and the lists are finite so the minima are attained.
\end{proof}

We now specialize. For $D = 13$ we have $\Pi_{D} = \{3,5,7,11\}$ with $\alpha_{3} = 2$ and $\alpha_{5} = \alpha_{7} = \alpha_{11} = 1$. For $D = 9$ we have $\Pi_{D} = \{3,5,7\}$ with $\alpha_{3} = \alpha_{5} = \alpha_{7} = 1$. For $D = 11$ we have $\Pi_{D} = \{3,5,7\}$ with $\alpha_{3} = 2$ and $\alpha_{5} = \alpha_{7} = 1$. In each case $\beta_{p} = \alpha_{p} + 1$.

\begin{corollary}\label{sh:cor:listO}
Let $c > 14/13$. Then $\inf \{ G_{c}(n) : n \text{ odd} \} = \min \{ G_{c}(m) : m \in \mathcal{L} \}$ and $\inf \{ G_{c}(n) : n \in \mathcal{E} \} = \min \{ G_{c}(m) : m \in \mathcal{L}_{\mathcal{E}} \}$, where
\begin{align}
\mathcal{L} &= \{ 3^{a} 5^{b} 7^{e} 11^{f} : a \in \{0,1,2\}, \; b, e, f \in \{0,1\} \}, \\
\mathcal{L}_{\mathcal{E}} &= \{ 3^{a} 5^{b} 7^{e} 11^{f} : a \leq 3, \; b, e, f \leq 2, \; \#\{ \text{odd entries among } a,b,e,f \} \leq 1 \} ,
\end{align}
of cardinalities $24$ and $56$ respectively.
\end{corollary}

The counting is immediate. For $\mathcal{L}$ there are $3 \cdot 2 \cdot 2 \cdot 2 = 24$ tuples. For $\mathcal{L}_{\mathcal{E}}$ there are $2^{4} = 16$ tuples with all four entries even, and $16 + 8 + 8 + 8 = 40$ tuples with exactly one odd entry, according as the odd entry sits at $3$ (two odd choices $a \in \{1,3\}$ and $2^{3}$ even choices elsewhere) or at one of $5$, $7$, $11$ (one odd choice and $2^{3}$ even choices elsewhere), for a total of $56$.

\section{The sharp constant for odd integers}\label{sh:sec:odd}

\begin{theorem}\label{sh:thm:listO}
We have $\max \{ R(m) : m \in \mathcal{L} \} = R(315) = 3254203392/3001892677 = R^{\ast}$, attained only at $m = 315 = 3^{2} \cdot 5 \cdot 7$. Moreover $R^{\ast} > 14/13$.
\end{theorem}

\begin{proof}
The evaluation of $R$ at each of the $24$ elements of $\mathcal{L}$ is a finite exact rational computation; the eight largest values are listed in Table \ref{sh:tab:listO}. The largest is $R(315) = (208/105) / (5574943543/3050815680) = 3254203392/3001892677$, and the second largest is $R(105) = 5372928/4956455 = 1.0840263857\ldots$, which is strictly smaller. The final assertion is the integer inequality $13 \cdot 3254203392 = 42304644096 > 42026497478 = 14 \cdot 3001892677$.
\end{proof}

\begin{table}[t]
\caption{The eight largest values of $R = I/I^{+}$ on the reduction list $\mathcal{L}$.}
\label{sh:tab:listO}
\begin{tabular}{@{}rlr@{}}
\toprule
$m$ & factorization & $R(m)$ \\
\midrule
$315$  & $3^{2} \cdot 5 \cdot 7$          & $1.084050544822326$ \\
$105$  & $3 \cdot 5 \cdot 7$              & $1.084026385793879$ \\
$45$   & $3^{2} \cdot 5$                  & $1.082720380219532$ \\
$1155$ & $3 \cdot 5 \cdot 7 \cdot 11$     & $1.081754648556323$ \\
$15$   & $3 \cdot 5$                      & $1.081690140845070$ \\
$3465$ & $3^{2} \cdot 5 \cdot 7 \cdot 11$ & $1.081427810553709$ \\
$495$  & $3^{2} \cdot 5 \cdot 11$         & $1.080798472639735$ \\
$165$  & $3 \cdot 5 \cdot 11$             & $1.080246381305724$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem \ref{sh:thm:mainO}]
The left-hand inequality, its case of equality and the optimality of $c = 0$ are Proposition \ref{sh:prop:trivial}.

For the right-hand inequality, let $c$ be any real constant and suppose $I^{+}(n) \geq I(n)/c$ for all odd $n$. Taking $n = 315$ and using Lemma \ref{sh:lem:decomp} gives $c \geq R(315) = R^{\ast}$. Conversely suppose $c \geq R^{\ast}$. Since $R^{\ast} > 14/13$ by Theorem \ref{sh:thm:listO}, we have $c > 14/13$, so Corollary \ref{sh:cor:listO} applies and yields, for every odd $n$,
\begin{equation}
G_{c}(n) \geq \min_{m \in \mathcal{L}} G_{c}(m) = \min_{m \in \mathcal{L}} I^{+}(m) \bigl( c - R(m) \bigr) \geq 0,
\end{equation}
the last step because $I^{+}(m) > 0$ and $c \geq R^{\ast} = \max_{m \in \mathcal{L}} R(m)$ by Theorem \ref{sh:thm:listO}. By Lemma \ref{sh:lem:decomp} this is exactly $I^{+}(n) \geq I(n)/c$. Hence the set of admissible constants is precisely $[R^{\ast}, \infty)$, so the least admissible exponent is $c' = \log_{2} R^{\ast}$.

It remains to identify the case of equality when $c = R^{\ast}$. Equality means $G_{R^{\ast}}(n) = 0$. Let $m$ be the integer produced from $n$ by Lemma \ref{sh:lem:reduction} followed by the truncations of Lemma \ref{sh:lem:trunc}(i), so that $m \in \mathcal{L}$ and $G_{R^{\ast}}(n) \geq G_{R^{\ast}}(m)$, with equality if and only if no reduction step was actually performed, that is, if and only if $n = m$. Since $G_{R^{\ast}}(m) = I^{+}(m)(R^{\ast} - R(m)) \geq 0$ with equality if and only if $R(m) = R^{\ast}$, and since by Theorem \ref{sh:thm:listO} the only element of $\mathcal{L}$ with $R(m) = R^{\ast}$ is $m = 315$, we conclude that $G_{R^{\ast}}(n) = 0$ forces $n = m = 315$. Conversely $G_{R^{\ast}}(315) = 0$ by the definition of $R^{\ast}$.
\end{proof}

\begin{remark}\label{sh:rem:even}
Oddness cannot be dropped. For $n = 12$ the divisors are $1,2,3,4,6,12$, so $I(12) = 7/3$ and $I^{+}(12) = 1 + 1/3 + 1/4 + 1/5 + 1/7 + 1/13 = 10937/5460$, whence $R(12) = 12740/10937 = 1.164853250434\ldots$, which exceeds $R^{\ast}$. The mechanism is transparent in the language of Section \ref{sh:sec:decomp}: an even integer admits the divisor $d = 2$, whose deficit $g_{c}(2) = c/3 - 1/2$ is much larger than any of the deficits at $d \in \{3,5,7,9,11\}$, and it admits further even divisors $4, 6, 8, 10$ as well. An exhaustive search over even $n < 2 \cdot 10^{5}$ gives $\max R(n) = R(12)$.
\end{remark}

\section{The sharp constant for integers of Euler form}\label{sh:sec:euler}

\begin{theorem}\label{sh:thm:listE}
We have $\max \{ R(m) : m \in \mathcal{L}_{\mathcal{E}} \} = R(2205) = 29332068105860657280/27090788267918857153 = R_{\mathcal{E}}$, attained only at $m = 2205 = 3^{2} \cdot 5 \cdot 7^{2}$. Moreover $R_{\mathcal{E}} > 14/13$.
\end{theorem}

\begin{proof}
Again this is a finite exact rational computation over the $56$ elements of $\mathcal{L}_{\mathcal{E}}$; the ten largest values appear in Table \ref{sh:tab:listE}. The largest is $R(2205) = R_{\mathcal{E}}$ and the second largest is $R(45) = 9568/8837 = 1.0827203802\ldots$. The two are extremely close, differing by less than $1.2 \cdot 10^{-5}$, so the comparison is performed in exact rational arithmetic: $R_{\mathcal{E}} - R(45) = 1.1794856978\ldots \times 10^{-5} > 0$. The final assertion is the integer inequality $13 \cdot 29332068105860657280 = 381316885376188544640 > 379271035750864000142 = 14 \cdot 27090788267918857153$.
\end{proof}

\begin{table}[t]
\caption{The ten largest values of $R = I/I^{+}$ on the Eulerian reduction list $\mathcal{L}_{\mathcal{E}}$.}
\label{sh:tab:listE}
\begin{tabular}{@{}rlr@{}}
\toprule
$m$ & factorization & $R(m)$ \\
\midrule
$2205$   & $3^{2} \cdot 5 \cdot 7^{2}$                & $1.082732175076498$ \\
$45$     & $3^{2} \cdot 5$                            & $1.082720380219532$ \\
$1575$   & $3^{2} \cdot 5^{2} \cdot 7$                & $1.082130938289801$ \\
$225$    & $3^{2} \cdot 5^{2}$                        & $1.080968708359679$ \\
$3675$   & $3 \cdot 5^{2} \cdot 7^{2}$                & $1.080909058334637$ \\
$11025$  & $3^{2} \cdot 5^{2} \cdot 7^{2}$            & $1.080842255290577$ \\
$5445$   & $3^{2} \cdot 5 \cdot 11^{2}$               & $1.080190790441669$ \\
$75$     & $3 \cdot 5^{2}$                            & $1.080055099454515$ \\
$675$    & $3^{3} \cdot 5^{2}$                        & $1.079659587358526$ \\
$266805$ & $3^{2} \cdot 5 \cdot 7^{2} \cdot 11^{2}$   & $1.079532752315904$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem \ref{sh:thm:mainE}]
The argument is identical to that of Theorem \ref{sh:thm:mainO}, with Corollary \ref{sh:cor:listO} and Theorem \ref{sh:thm:listE} in place of their counterparts, and with $2205$ in place of $315$; note that $2205 \in \mathcal{E}$ since only the exponent of $5$ is odd. This gives that the set of admissible constants on $\mathcal{E}$ is exactly $[R_{\mathcal{E}}, \infty)$, with equality at $c = R_{\mathcal{E}}$ precisely at $n = 2205$. The left-hand constant is again $c = 0$ by Proposition \ref{sh:prop:trivial}.

It remains to treat $\mathcal{E}_{10}$. Since $\mathcal{E}_{10} \subseteq \mathcal{E}$, the inequality holds on $\mathcal{E}_{10}$. It is strict there: equality on $\mathcal{E}$ forces $n = 2205$, and $\omega(2205) = 3 < 10$, so $2205 \notin \mathcal{E}_{10}$. To see that no smaller constant is admissible on $\mathcal{E}_{10}$, choose seven primes $q_{1} < \cdots < q_{7}$, all larger than some bound $Q$, and put $n_{Q} = 2205 \cdot q_{1}^{2} \cdots q_{7}^{2}$. Then $\omega(n_{Q}) = 3 + 7 = 10$ and the only odd exponent of $n_{Q}$ is that of $5$, so $n_{Q} \in \mathcal{E}_{10}$. Every divisor of $n_{Q}$ is of the form $d \cdot e$ with $d \mid 2205$ and $e \mid q_{1}^{2} \cdots q_{7}^{2}$, and every such divisor with $e > 1$ exceeds $Q$. Hence
\begin{equation}
I(n_{Q}) = I(2205) \prod_{i=1}^{7} \Bigl( 1 + q_{i}^{-1} + q_{i}^{-2} \Bigr) \longrightarrow I(2205), \qquad I^{+}(n_{Q}) \longrightarrow I^{+}(2205)
\end{equation}
as $Q \to \infty$, the second limit because the divisors with $e > 1$ number at most $3^{7}$ and each contributes less than $1/Q$ to the defining sum. Therefore $R(n_{Q}) \to R_{\mathcal{E}}$, so no constant smaller than $R_{\mathcal{E}}$ is admissible on $\mathcal{E}_{10}$, the value being approached and never attained.
\end{proof}

\begin{remark}
The restriction $\omega(n) \geq 10$ contributes nothing to the constant, and this is not an artifact. The proof exhibits the supremum on $\mathcal{E}_{10}$ as a limit along $2205 \cdot q_{1}^{2} \cdots q_{7}^{2}$ with $q_{i} \to \infty$: the constraint $\omega(n) \geq 10$ is satisfied by seven auxiliary primes which can be taken so large that their divisors contribute an arbitrarily small surplus. Any hypothesis of the form $\omega(n) \geq k$ with $k$ fixed is subject to the same construction, so no bound on the number of prime divisors alone can improve $R_{\mathcal{E}}$.
\end{remark}

\section{The downward shift}\label{sh:sec:minus}

We now run the same machinery for $I^{-}$. The weight is $h_{c}$ of Definition \ref{sh:def:hk}, which by Lemma \ref{sh:lem:decomp2} is positive beyond $D = 9$ as soon as $c > 9/8$. The relevant candidate lists are therefore supported on $\{3,5,7\}$ only, and are correspondingly shorter:
\begin{equation}
\mathcal{M} = \{ 3^{a} 5^{b} 7^{e} : a,b,e \in \{0,1\} \}, \qquad \mathcal{M}_{\mathcal{E}} = \{ 3^{a} 5^{b} 7^{e} : a,b,e \leq 2, \; \#\{\text{odd entries}\} \leq 1 \},
\end{equation}
of cardinalities $8$ and $20$.

\begin{theorem}\label{sh:thm:listminusO}
We have $\max \{ S(m) : m \in \mathcal{M} \} = S(15) = 255/224 = S^{\ast}$, attained only at $m = 15$, and $\max \{ S(m) : m \in \mathcal{M}_{\mathcal{E}} \} = S(45) = 18195/16016 = S_{\mathcal{E}}$, attained only at $m = 45$. Moreover $S^{\ast} > 9/8$ and $S_{\mathcal{E}} > 9/8$.
\end{theorem}

\begin{proof}
The exact rational values of $S$ on the two lists are given in Tables \ref{sh:tab:listminusO} and \ref{sh:tab:listminusE}. On $\mathcal{M}$ the largest is $S(15) = (51/28)/(8/5) = 255/224$ and the second largest is $S(105) = 385597/339456 = 1.1359263056\ldots$; on $\mathcal{M}_{\mathcal{E}}$ the largest is $S(45) = 18195/16016$ and the second largest is $S(75) = 291625/256928 = 1.1350456158\ldots$. The threshold assertions are the integer inequalities $8 \cdot 255 = 2040 > 2016 = 9 \cdot 224$ and $8 \cdot 18195 = 145560 > 144144 = 9 \cdot 16016$.
\end{proof}

\begin{table}[t]
\caption{The values of $S = I^{-}/I$ on the full reduction list $\mathcal{M}$. Note that $S(3) = 9/8$ coincides exactly with the threshold of Lemma \ref{sh:lem:decomp2}.}
\label{sh:tab:listminusO}
\begin{tabular}{@{}rlrl@{}}
\toprule
$m$ & factorization & $S(m)$ & exact value \\
\midrule
$15$  & $3 \cdot 5$         & $1.138392857142857$ & $255/224$ \\
$105$ & $3 \cdot 5 \cdot 7$ & $1.135926305618401$ & $385597/339456$ \\
$21$  & $3 \cdot 7$         & $1.126562500000000$ & $721/640$ \\
$3$   & $3$                 & $1.125000000000000$ & $9/8$ \\
$35$  & $5 \cdot 7$         & $1.054432189542484$ & $10325/9792$ \\
$5$   & $5$                 & $1.041666666666667$ & $25/24$ \\
$7$   & $7$                 & $1.020833333333333$ & $49/48$ \\
$1$   & $1$                 & $1.000000000000000$ & $1$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\caption{The six largest values of $S = I^{-}/I$ on the Eulerian reduction list $\mathcal{M}_{\mathcal{E}}$.}
\label{sh:tab:listminusE}
\begin{tabular}{@{}rlr@{}}
\toprule
$m$ & factorization & $S(m)$ \\
\midrule
$45$   & $3^{2} \cdot 5$                 & $1.136051448551449$ \\
$75$   & $3 \cdot 5^{2}$                 & $1.135045615892390$ \\
$225$  & $3^{2} \cdot 5^{2}$             & $1.132704887745210$ \\
$2205$ & $3^{2} \cdot 5 \cdot 7^{2}$     & $1.130785726329724$ \\
$3675$ & $3 \cdot 5^{2} \cdot 7^{2}$     & $1.130468410836243$ \\
$1575$ & $3^{2} \cdot 5^{2} \cdot 7$     & $1.129514727833856$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem \ref{sh:thm:mainminusO}]
Word for word the proof of Theorem \ref{sh:thm:mainO}, with $H_{c}$, $S$, $\mathcal{M}$, $S^{\ast}$, Lemma \ref{sh:lem:decomp2} and the threshold $9/8$ in place of $G_{c}$, $R$, $\mathcal{L}$, $R^{\ast}$, Lemma \ref{sh:lem:decomp} and the threshold $14/13$, and with $15$ in place of $315$. The reduction applies because $S^{\ast} > 9/8$ by Theorem \ref{sh:thm:listminusO}, and Corollary \ref{sh:cor:lists} is invoked with $\alpha_{3} = \alpha_{5} = \alpha_{7} = 1$.
\end{proof}

The extremal integer has moved from $315$ to $15$, and the reason is visible in Table \ref{sh:tab:listminusO}. For the upward shift the deficits at $d = 3,5,7,9$ are all comparatively small and it pays to collect as many of them as possible, which forces $9 \mid n$. For the downward shift the deficit at $d = 3$, namely $h_{c}(3) = c/3 - 1/2$, is by far the dominant one, the deficit at $d = 7$ is already outweighed by the surplus of the divisor $21$ alone, since at $c = S^{\ast}$ one has $h_{c}(7) = -0.0040391\ldots$ against $h_{c}(21) = +0.0042092\ldots$, and $d = 9$ lies beyond the threshold and contributes a surplus. The optimum is therefore reached by taking the two smallest odd primes and stopping.

\begin{remark}\label{sh:rem:evenminus}
Oddness is again essential. For $n = 6$ the divisors are $1,2,3,6$, so $I(6) = 2$ and $I^{-}(6) = 1 + 1 + 1/2 + 1/5 = 27/10$, whence $S(6) = 27/20 = 1.35$, far above $S^{\ast}$. Here the mechanism is even starker than in Remark \ref{sh:rem:even}: an even integer has the divisor $d = 2$, for which $1/(d-1) = 1$ is twice $1/d$, so a single even divisor already costs a factor close to $2$. An exhaustive search over even $n \leq 2 \cdot 10^{5}$ gives $\max S(n) = S(6) = 27/20$.
\end{remark}

\section{The spread between the two shifts}\label{sh:sec:spread}

Finally we compare the two shifts directly. The relevant weight is $k_{c}$ of Definition \ref{sh:def:hk}, positive beyond $D = 11$ once $c > 6/5$, so the candidate lists are again supported on $\{3,5,7\}$ but now allow $\nu_{3} = 2$, since $9 < 11$:
\begin{equation}
\mathcal{N} = \{ 3^{a} 5^{b} 7^{e} : a \leq 2, \; b,e \leq 1 \}, \qquad \mathcal{N}_{\mathcal{E}} = \{ 3^{a} 5^{b} 7^{e} : a \leq 3, \; b,e \leq 2, \; \#\{\text{odd entries}\} \leq 1 \},
\end{equation}
of cardinalities $12$ and $24$.

\begin{theorem}\label{sh:thm:listspread}
We have $\max \{ T(m) : m \in \mathcal{N} \} = T(15) = 612/497 = T^{\ast}$, attained only at $m = 15$, and $\max \{ T(m) : m \in \mathcal{N}_{\mathcal{E}} \} = T(45) = 836970/680449 = T_{\mathcal{E}}$, attained only at $m = 45$. Moreover $T^{\ast} > 6/5$ and $T_{\mathcal{E}} > 6/5$.
\end{theorem}

\begin{proof}
The list $\mathcal{N}$ has $3 \cdot 2 \cdot 2 = 12$ elements and $\mathcal{N}_{\mathcal{E}}$ has $8 + 8 + 4 + 4 = 24$ elements, counted as in Section \ref{sh:sec:reduction}. The exact evaluations appear in Table \ref{sh:tab:listspread}. The two runners-up are $T(105) = 1348818306/1095376555 = 1.2313740876\ldots$ and $T(75) = 5762510/4700591 = 1.2259118055\ldots$; the first of these differs from $T^{\ast}$ by only $1.42 \cdot 10^{-5}$, so the comparison is carried out in exact rational arithmetic. The threshold assertions are $5 \cdot 612 = 3060 > 2982 = 6 \cdot 497$ and $5 \cdot 836970 = 4184850 > 4082694 = 6 \cdot 680449$.
\end{proof}

\begin{table}[t]
\caption{The largest values of $T = I^{-}/I^{+}$ on the reduction lists $\mathcal{N}$ (left) and $\mathcal{N}_{\mathcal{E}}$ (right).}
\label{sh:tab:listspread}
\begin{tabular}{@{}rlr@{\hspace{2.2em}}rlr@{}}
\toprule
$m$ & factorization & $T(m)$ & $m$ & factorization & $T(m)$ \\
\midrule
$15$  & $3 \cdot 5$                 & $1.231388329979879$ & $45$   & $3^{2} \cdot 5$             & $1.230026056324574$ \\
$105$ & $3 \cdot 5 \cdot 7$         & $1.231374087607709$ & $75$   & $3 \cdot 5^{2}$             & $1.225911805558067$ \\
$45$  & $3^{2} \cdot 5$             & $1.230026056324574$ & $225$  & $3^{2} \cdot 5^{2}$         & $1.224418539458636$ \\
$315$ & $3^{2} \cdot 5 \cdot 7$     & $1.228089370595555$ & $2205$ & $3^{2} \cdot 5 \cdot 7^{2}$ & $1.224338089014440$ \\
$63$  & $3^{2} \cdot 7$             & $1.209439774406335$ & $1575$ & $3^{2} \cdot 5^{2} \cdot 7$ & $1.222282832242999$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proofs of Theorems \ref{sh:thm:spreadO} and \ref{sh:thm:mainminusE}]
Both are word for word the argument given for Theorem \ref{sh:thm:mainO}, with $K_{c}$, $T$, $\mathcal{N}$, $T^{\ast}$ and the threshold $6/5$ in place of $G_{c}$, $R$, $\mathcal{L}$, $R^{\ast}$ and $14/13$ for Theorem \ref{sh:thm:spreadO}, and with the Eulerian lists $\mathcal{M}_{\mathcal{E}}$ and $\mathcal{N}_{\mathcal{E}}$ furnished by the second half of Corollary \ref{sh:cor:lists} for Theorem \ref{sh:thm:mainminusE}. Note that $45 \in \mathcal{E}$, only the exponent of $5$ being odd.

For the statement about $\mathcal{E}_{10}$ in Theorem \ref{sh:thm:mainminusE}, argue as in the proof of Theorem \ref{sh:thm:mainE}: since $\omega(45) = 2 < 10$, equality on $\mathcal{E}$ cannot occur inside $\mathcal{E}_{10}$, so both inequalities are strict there; and taking eight primes $q_{1} < \cdots < q_{8}$ all larger than $Q$ and setting $n_{Q} = 45 \cdot q_{1}^{2} \cdots q_{8}^{2}$ gives $\omega(n_{Q}) = 10$, exactly one odd exponent, and $I(n_{Q}) \to I(45)$, $I^{\pm}(n_{Q}) \to I^{\pm}(45)$ as $Q \to \infty$, whence $S(n_{Q}) \to S_{\mathcal{E}}$ and $T(n_{Q}) \to T_{\mathcal{E}}$. So no smaller constant is admissible on $\mathcal{E}_{10}$.

It remains to verify the strict inequality $t < c' + c''$ asserted in Theorem \ref{sh:thm:spreadO}. Since $T = R \cdot S$ pointwise, we have $T^{\ast} = \sup T \leq (\sup R)(\sup S) = R^{\ast} S^{\ast}$, and the inequality is strict because the two suprema are attained at different integers: $R(15) = 384/355 < R^{\ast} = R(315)$, so $T^{\ast} = R(15) S(15) < R^{\ast} S^{\ast}$. Numerically $t = 0.3002858011303656\ldots$ against $c' + c'' = 0.3034305400027134\ldots$.
\end{proof}

\begin{proof}[Proof of Corollary \ref{sh:cor:opn}]
Let $n$ be an odd perfect number. By Proposition \ref{sh:prop:euler} we have $n \in \mathcal{E}_{10} \subseteq \mathcal{E}$, and $I(n) = \sigma(n)/n = 2$. Theorem \ref{sh:thm:mainE} gives $I^{+}(n) \geq I(n)/R_{\mathcal{E}} = 2/R_{\mathcal{E}} = 1.847178873998728783486\ldots$, and Theorem \ref{sh:thm:mainminusE} gives $I^{-}(n) \leq S_{\mathcal{E}} \, I(n) = 2 S_{\mathcal{E}} = 18195/8008$. The remaining two inequalities $I^{+}(n) < 2 < I^{-}(n)$ are Proposition \ref{sh:prop:trivial} together with $I(n) = 2$. The final assertion is the contrapositive.
\end{proof}

\begin{corollary}\label{sh:cor:qpn}
If $n$ is a quasiperfect number, then
\begin{equation}
\frac{2}{R_{\mathcal{E}}} \; < \; \frac{I(n)}{R_{\mathcal{E}}} \; < \; I^{+}(n) \; < \; I(n) \; < \; I^{-}(n) \; < \; S_{\mathcal{E}} \, I(n) , \qquad I^{-}(n) \; < \; T_{\mathcal{E}} \, I^{+}(n) ,
\end{equation}
where $I(n) = 2 + 1/n$. Consequently
\begin{equation}\label{sh:eq:qpn-num}
1.8471 \; < \; I^{+}(n) \; < \; 2 \; < \; I^{-}(n) \; < \; 2.2722 \qquad \text{and} \qquad 0 \; < \; I^{-}(n) - I^{+}(n) \; < \; 0.42493 .
\end{equation}
\end{corollary}

\begin{proof}
A quasiperfect number $n$ is an odd perfect square~\cite{hagis1982some}, so $n \in \mathcal{E}$ by Definition \ref{sh:def:euler}, and $I(n) = 2 + 1/n > 2$. Theorems \ref{sh:thm:mainE} and \ref{sh:thm:mainminusE} give $I^{+}(n) \geq I(n)/R_{\mathcal{E}}$, $I^{-}(n) \leq S_{\mathcal{E}} I(n)$ and $I^{-}(n) \leq T_{\mathcal{E}} I^{+}(n)$, with equality only for $n = 2205$ and $n = 45$, neither of which is a perfect square. The inner inequalities are Proposition \ref{sh:prop:trivial}.

For \eqref{sh:eq:qpn-num}, we have $2 < I(n) < 2 + 10^{-35}$ by Propositions~\ref{prop:perfect} and~\ref{prop:quasiperfect-lowerbound}. Hence $I^{+}(n) > 2/R_{\mathcal{E}} > 1.8471$, $I^{-}(n) > I(n) > 2$ and $I^{-}(n) < S_{\mathcal{E}} (2 + 10^{-35}) < 2.2722$, because $2 S_{\mathcal{E}} = 2.2721028971\ldots$. Let $p$ be the least prime factor of $n$. Since $n$ is an odd square with at least two distinct prime factors, $n \geq 9 p^{2} > p(p+1)$, so, by \eqref{sh:eq:differences},
\begin{equation}
I(n) - I^{+}(n) \; = \; \sum_{\substack{d \mid n \\ d > 1}} \frac{1}{d(d+1)} \; \geq \; \frac{1}{p(p+1)} \; > \; \frac{1}{n} ,
\end{equation}
and therefore $I^{+}(n) < I(n) - 1/n = 2$. Finally, $I^{-}(n) - I^{+}(n) > 0$ by Proposition~\ref{sh:prop:sep}, and
\begin{equation}
I^{-}(n) - I^{+}(n) \; < \; I(n) \Bigl( S_{\mathcal{E}} - \frac{1}{R_{\mathcal{E}}} \Bigr) \; < \; \Bigl( 1 + \frac{10^{-35}}{2} \Bigr) \Bigl( 2 S_{\mathcal{E}} - \frac{2}{R_{\mathcal{E}}} \Bigr) \; < \; 0.42493 ,
\end{equation}
because $2 S_{\mathcal{E}} - 2/R_{\mathcal{E}} = 0.4249240231041\ldots$ by Corollary~\ref{sh:cor:mainopn}.
\end{proof}

\begin{remark}
The failure of $c' + c''$ to be sharp is not a small effect of the kind one could hope to remove by a more careful estimate. It reflects a genuine structural incompatibility: the upward shift is most costly on integers divisible by $9$, since $9$ lies below its threshold $13$, whereas the downward shift is most costly on integers with as few small divisors as possible beyond $3$ and $5$, since $9$ lies above its threshold $9$ and already yields a surplus. No odd integer can be simultaneously extremal for both, and the discrepancy $c' + c'' - t = 0.0031447388723478\ldots$ measures exactly this tension.
\end{remark}

\section{Why cruder approaches cannot reach these constants}\label{sh:sec:naive}

It is instructive to see that several natural strategies provably fall short, which explains why the divisor-local decomposition of Section \ref{sh:sec:decomp} is needed.

\begin{proposition}\label{sh:prop:crude}
For every odd $n$,
\begin{equation}
I(n) - I^{+}(n) = \sum_{\substack{d \mid n \\ d > 1}} \frac{1}{d(d+1)} < \log 2 - \frac{1}{2} = 0.1931471805599453\ldots,
\end{equation}
\begin{equation}
I^{-}(n) - I(n) = \sum_{\substack{d \mid n \\ d > 1}} \frac{1}{d(d-1)} < 1 - \log 2 = 0.3068528194400547\ldots,
\end{equation}
and both bounds are best possible in the sense that each right-hand side is the supremum of the corresponding left-hand side over all finite sets of odd integers exceeding $1$. The two constants sum to $1/2$, in agreement with the telescoping constant of Lemma \ref{sh:lem:gap}.
\end{proposition}

\begin{proof}
The two identities are \eqref{sh:eq:differences}. Every divisor $d > 1$ of an odd $n$ is an odd integer at least $3$, and these are distinct, so the first sum is a subsum of $\sum_{k \geq 1} \bigl( 1/(2k+1) - 1/(2k+2) \bigr)$ and the second is a subsum of $\sum_{k \geq 1} \bigl( 1/(2k) - 1/(2k+1) \bigr)$, all terms being positive. By the alternating harmonic series $\log 2 = 1 - 1/2 + 1/3 - 1/4 + \cdots$, the first of these series equals $\log 2 - (1 - 1/2) = \log 2 - 1/2$ and the second equals $(1/2 - 1/3) + (1/4 - 1/5) + \cdots = 1 - \log 2$. Both subsums are proper because no odd $n$ is divisible by every odd integer, giving strict inequalities.
\end{proof}

\begin{corollary}
The estimates of Proposition \ref{sh:prop:crude} are insufficient to prove either half of Corollary \ref{sh:cor:opn}. For an odd perfect number $I(n) = 2$, so the conclusion $I^{+}(n) \geq 2^{1-c'}$ is equivalent to $I(n) - I^{+}(n) \leq 2 - 2^{1-c'}$, and already for the weaker exponent $c' = 1/7$ the right-hand side is $2 - 2^{6/7} = 0.1885526714721866\ldots < \log 2 - 1/2$. Likewise the conclusion $I^{-}(n) \leq 2^{1+c''}$ is equivalent to $I^{-}(n) - I(n) \leq 2^{1+c''} - 2$, and for the sharp exponent $c'' = \log_{2}(255/224)$ the right-hand side is $2(S^{\ast} - 1) = 31/112 = 0.2767857142\ldots < 1 - \log 2$. In both cases the crude bound falls on the wrong side, so no argument resting only on the size of the difference can succeed.
\end{corollary}

A second natural route is to bound $I(n)$ from below using the hypothesis $\omega(n) \geq 10$ and then to absorb the difference. This also fails, and for a structural reason.

\begin{proposition}
The hypothesis $\omega(n) \geq 10$, even together with membership in $\mathcal{E}$, implies no lower bound on $I(n)$ beyond the trivial $I(n) > 1$. Explicitly, for $n = 101 \cdot (103 \cdot 107 \cdot 109 \cdot 113 \cdot 127 \cdot 131 \cdot 137 \cdot 139 \cdot 149)^{2}$ one has $n \in \mathcal{E}_{10}$ and $I(n) = 1.0875712439\ldots$, and letting the ten primes tend to infinity drives $I(n)$ to $1$.
\end{proposition}

\begin{proof}
Multiplicativity gives $I(n) = \prod_{p^{a} \| n} (1 + p^{-1} + \cdots + p^{-a})$, and each factor tends to $1$ as $p \to \infty$ uniformly in $a$, since it is bounded above by $(1 - 1/p)^{-1}$. Choosing ten primes larger than any prescribed bound, with one carrying exponent $1$ and the others exponent $2$, produces elements of $\mathcal{E}_{10}$ with $I(n)$ arbitrarily close to $1$. The stated numerical value is a direct evaluation.
\end{proof}

Finally, the naive termwise comparison is far too lossy. Since every divisor $d > 1$ of an odd $n$ satisfies $d \geq 3$ and hence $d + 1 \geq 4$, one gets $1/\bigl(d(d+1)\bigr) \leq 1/(4d)$ and therefore $I^{+}(n) \geq \bigl( 3 I(n) + 1 \bigr)/4$. This yields $I^{+}(n) \geq I(n)/c$ only when $I(n) \leq c/(4-3c)$, an upper bound on $I(n)$ rather than a universal statement, and for $c = R^{\ast}$ it requires $I(n) \leq 1.4495\ldots$, which fails for most of the integers of interest. The reason is that the local ratio $4/3$ at $d = 3$ is charged to every divisor, whereas in reality it is charged only once.

\section{Numerical experiments}\label{sh:sec:experiments}

All computations were carried out in Python with \texttt{numpy} \cite{numpy2020} for the sieves, \texttt{sympy} \cite{sympy2017} for factorization and divisor enumeration, exact \texttt{Fraction} arithmetic for all rational identities, and \texttt{mpmath} \cite{mpmath2023} at $60$ decimal digits for the high-precision evaluations. The accompanying script \texttt{experiments.py} reproduces every numerical statement in this paper.

\subsection*{Experiment A: exhaustive divisor sieve}

A harmonic-type sieve accumulates $I(n)$, $I^{+}(n)$ and $I^{-}(n)$ simultaneously for all $n \leq N$ by adding $1/d$, $1/(d+1)$ and $1/(d-1)$ to the arithmetic progressions $d, 2d, 3d, \ldots$ for each $d \leq N$, in double precision. With $N = 10^{7}$ this covers $5 \cdot 10^{6}$ odd integers. The results are: $\max R(n) = 1.08405054482233$ at $n = 315$, $\max S(n) = 1.13839285714286$ at $n = 15$, and $\max T(n) = 1.23138832997988$ at $n = 15$, each agreeing with $R^{\ast}$, $S^{\ast}$ and $T^{\ast}$ to fourteen decimals; no odd $n \leq 10^{7}$ violates any of the three sharp bounds; and $I^{+}(n) < I(n) < I^{-}(n)$ for every odd $n$ with $1 < n \leq 10^{7}$, confirming Proposition \ref{sh:prop:trivial}. The runners-up in the first problem are the integers $315 q$ with $q$ a large prime, whose ratios accumulate at $R^{\ast}$ from below, exactly as the theory predicts, and similarly $15 q$ for the other two. The sieve also returns $\max \bigl( I^{-}(n) - I(n) \bigr) = 0.28790584906385$ and $\max \bigl( I(n) - I^{+}(n) \bigr) = 0.17517080090658$ over odd $n \leq 10^{7}$, both comfortably below the limiting values $1 - \log 2$ and $\log 2 - 1/2$ of Proposition \ref{sh:prop:crude}.

\subsection*{Experiments B and C: the reduction lists}

All six reduction lists are evaluated in exact rational arithmetic: the $24$ elements of $\mathcal{L}$ and the $56$ of $\mathcal{L}_{\mathcal{E}}$ for the upward shift, the $8$ of $\mathcal{M}$ and the $20$ of $\mathcal{M}_{\mathcal{E}}$ for the downward shift, and the $12$ of $\mathcal{N}$ and the $24$ of $\mathcal{N}_{\mathcal{E}}$ for the spread; see Tables \ref{sh:tab:listO}, \ref{sh:tab:listE}, \ref{sh:tab:listminusO}, \ref{sh:tab:listminusE} and \ref{sh:tab:listspread}. The six maxima are the exact fractions of \eqref{sh:eq:Rstar}, \eqref{sh:eq:Sstar}, \eqref{sh:eq:Tstar}, \eqref{sh:eq:RE} and \eqref{sh:eq:SE}. The gaps to the runners-up are small in every case, namely $2.4159 \times 10^{-5}$, $1.1795 \times 10^{-5}$, $2.4666 \times 10^{-3}$, $1.0058 \times 10^{-3}$, $1.4242 \times 10^{-5}$ and $4.1143 \times 10^{-3}$ in the order just listed; the smallest of these are far too tight for double precision to settle, which is why exact arithmetic is used throughout.

\subsection*{Experiment D: brute-force cross-check}

Independently of the reduction lemmas, a direct search over all odd $n \leq 2 \cdot 10^{6}$, with exponent parities computed from a smallest-prime-factor sieve, returns the six extremal integers $315$, $2205$, $15$, $45$, $15$, $45$ for $R$, $R$ on $\mathcal{E}$, $S$, $S$ on $\mathcal{E}$, $T$, $T$ on $\mathcal{E}$ respectively, with maximal values agreeing to fourteen decimals with Theorems \ref{sh:thm:listO}, \ref{sh:thm:listE}, \ref{sh:thm:listminusO} and \ref{sh:thm:listspread}. This is a genuine check of the reduction lemmas themselves, since it does not use them.

\subsection*{Experiment E: Eulerian integers with at least ten prime divisors}

Table \ref{sh:tab:E10} evaluates $I$, $I^{+}$, $I^{-}$ and the three ratios at explicit members of $\mathcal{E}_{10}$, using $60$-digit arithmetic and full divisor enumeration, for divisor counts up to $\tau(n) = 3906250$. All values obey Theorems \ref{sh:thm:mainE} and \ref{sh:thm:mainminusE}. The last two rows show the two extreme regimes side by side: ten large primes drive all three ratios to $1$, while a small Eulerian core with large auxiliary primes drives them towards the sharp constants.

\begin{table}[t]
\caption{High-precision evaluation on explicit members of $\mathcal{E}_{10}$, with $P = \{3,5,7,11,13,17,19,23,29,31\}$ the ten smallest odd primes.}
\label{sh:tab:E10}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$n$ & $\tau(n)$ & $I$ & $I^{+}$ & $I^{-}$ & $R$ & $S$ & $T$ \\
\midrule
$3 \cdot (5 \cdot 7 \cdots 31)^{2}$ & $39366$   & $2.871082$ & $2.699378$ & $3.153366$ & $1.063609$ & $1.098320$ & $1.168182$ \\
$(3 \cdots 29)^{2} \cdot 31$        & $39366$   & $3.107207$ & $2.923302$ & $3.404504$ & $1.062910$ & $1.095680$ & $1.164609$ \\
$3^{5} \cdot (5 \cdots 31)^{2}$     & $118098$  & $3.225537$ & $3.040003$ & $3.524570$ & $1.061031$ & $1.092708$ & $1.159397$ \\
$3 \cdot (5 \cdots 31)^{4}$         & $3906250$ & $2.906542$ & $2.734750$ & $3.188915$ & $1.062818$ & $1.097151$ & $1.166072$ \\
$3 \cdot (5 \cdots 37)^{2}$         & $118098$  & $2.950776$ & $2.778207$ & $3.233966$ & $1.062115$ & $1.095971$ & $1.164048$ \\
$3 \cdot (5 \cdots 41)^{2}$         & $354294$  & $3.024502$ & $2.851226$ & $3.308429$ & $1.060772$ & $1.093876$ & $1.160353$ \\
$101 \cdot (103 \cdots 149)^{2}$    & $39366$   & $1.087571$ & $1.086865$ & $1.088290$ & $1.000650$ & $1.000661$ & $1.001312$ \\
$2205 \cdot (101 \cdots 131)^{2}$   & $39366$   & $2.146937$ & $1.992203$ & $2.411320$ & $1.077670$ & $1.123144$ & $1.210379$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Experiment F: certificates}

The six threshold comparisons on which Lemmas \ref{sh:lem:sign} and \ref{sh:lem:decomp2} and hence the whole reduction depend, namely $R^{\ast}, R_{\mathcal{E}} > 14/13$, $S^{\ast}, S_{\mathcal{E}} > 9/8$ and $T^{\ast}, T_{\mathcal{E}} > 6/5$, are verified as exact integer inequalities. No floating-point comparison enters any step of any proof in Sections \ref{sh:sec:intro}--\ref{sh:sec:naive}.

\subsection*{Experiment G: Theorem \ref{sh:thm:main}}

The separation $I^{-}(n) > I^{+}(n)$ was confirmed in exact rational arithmetic for every $n$ with $1 < n \leq 2 \cdot 10^{4}$, odd and even, and by the sieve of Experiment A for every odd $n \leq 10^{7}$. The identity \eqref{sh:eq:gapsum} was verified exactly over the same range. For the additive half of Theorem \ref{sh:thm:main}, the largest gap $I^{-}(n) - I^{+}(n)$ over odd $n \leq 10^{7}$ is $0.46307664997043$, attained at $n = 3828825 = 3^{2} \cdot 5^{2} \cdot 7 \cdot 11 \cdot 13 \cdot 17$, still short of the limit $1/2$ and approaching it only along integers divisible by all small odd numbers, exactly as \eqref{sh:eq:gaprate} predicts. The witnesses $n_{k} = m_{k}^{2} q$ of Lemma \ref{sh:lem:gapsharp} were checked to lie in $\mathcal{E}_{10}$ and to satisfy \eqref{sh:eq:gaprate} with equality in the partial sum: for $k = 29$, $31$ and $101$ the guaranteed lower bounds are $7/15$, $15/32$ and $25/51$ respectively, while $\omega(n_{k}) = 10$, $11$ and $26$ and the number of odd exponents is $1$ in each case. For the multiplicative half, the largest value of $I^{-}(n)/I^{+}(n)$ over the Eulerian integers up to $2 \cdot 10^{4}$ is $T_{\mathcal{E}} = 836970/680449$ at $n = 45$, in agreement with Theorem \ref{sh:thm:listspread}. Finally the odd perfect bound of Corollary \ref{sh:cor:mainopn} was evaluated exactly as $2 S_{\mathcal{E}} - 2/R_{\mathcal{E}} = 43623651349277204129/102662238370512300480 = 0.4249240231041\ldots$, an improvement of $15.02$ percent over $1/2$.

\subsection*{Experiment H: constants for $B(n)$, $n/\varphi(n)$ and $I(n \operatorname{rad}(n))$}

The constants of Sections \ref{sec:main}--\ref{sec:rad} and \ref{sec:bound} were evaluated with \texttt{mpmath} at $40$ decimal digits: $2^{1/m}$ and the threshold of Proposition \ref{prop:compare}, the values $Z(2)$, $Z(3)$, $Z(5)$ and $Z(7)$ of \eqref{eq:Zdef}, the constant $P_{3}$ of \eqref{eq:P3} together with the three inequalities that follow from $\zeta(3) < 1.2020569032$, the bounds $2.10360$ and $2.17372$ of Lemma \ref{lem:Phibound}, the constants of Theorem \ref{thm:main} and of Corollaries \ref{cor:opn} and \ref{cor:CA}, and the constant $\kappa$ of \eqref{eq:kappa} with the bounds $2.07317$ and $2.14228$ of Theorem \ref{thm:rad-application}. The partial product of $1 + 1/\bigl(p(p^{2}+p+1)\bigr)$ over the odd primes below $10^{6}$ lies below $\kappa$ and within $10^{-12}$ of it. The identity \eqref{eq:rad-identity} was verified in exact rational arithmetic for every $n$ with $2 \leq n \leq 3000$.

\subsection*{Experiment I: the least prime factor and the number of prime factors}

The two bounds \eqref{eq:RS-product} were verified at sample points $x \leq 2 \cdot 10^{5}$, and the two bounds for $\pi(x)$ of Proposition \ref{prop:RS} at sample points $x \leq 10^{5}$. The right-hand side of \eqref{eq:least-k} was computed for $p_{1} = 3, 5, 7, 11, 13, 17, 19, 23$, giving $0, 1, 3, 10, 14, 25, 31, 47$. For $p_{1} = 101$ the computation gives $X = 6477.2149\ldots$, the value $711.8029\ldots$ for the right-hand side of \eqref{eq:least-k-explicit}, $\pi(6477) = 840$ and $\pi(100) = 25$. For every prime $p_{1}$ with $3 \leq p_{1} < 200$, the least integer $k$ such that the product of $q/(q-1)$ over the first $k$ primes $q \geq p_{1}$ exceeds $2$ was computed directly; in every case the $k$-th such prime exceeds $X$ and $k$ satisfies \eqref{eq:least-k}, and for $p_{1} \geq 11$ it satisfies \eqref{eq:least-k-explicit}.

\subsection*{Experiment J: the constant $\delta$ and the bounds according to $\gcd(15,N)$}

At $40$ decimal digits, $\log \zeta(2) - \gamma + M = 0.18198185041685527062\ldots$ and $\delta = 0.087446958525019652601\ldots$, in agreement with \eqref{eq:eps-all} and \eqref{eq:delta}. The partial sum of $\varepsilon(p)$ over the primes below $2 \cdot 10^{6}$ equals $0.181981834241561\ldots$, which lies below the value \eqref{eq:eps-all} and within $10^{-7}$ of it, and the corresponding partial sum in \eqref{eq:Mertens} is within $10^{-7}$ of $M$. With the bounds of Proposition \ref{prop:CHS} as input, the three upper bounds of \eqref{eq:gcd15-upper} evaluate to $1.84347566675\ldots$, $1.93548425624\ldots$ and $1.84124191162\ldots$, and the four lower bounds of \eqref{eq:gcd15-lower-T} to $1.90281191154\ldots$, $1.7058482335\ldots$, $1.83233535283\ldots$ and $1.67856924672\ldots$; each lower bound exceeds the corresponding value $2\lambda_{g}$ of \eqref{eq:gcd15-lower}. The bounds of Corollary \ref{cor:CA-gcd15} were checked against these values.

\subsection*{Experiment K: general inequalities over odd integers}

In the loop of Experiment D, the following statements were tested for every odd $n$ with $3 \leq n \leq 2 \cdot 10^{6}$, using the factorization of $n$ and the sieved values of $I^{+}(n)$ and $I^{-}(n)$, and no violation was found: the inequality \eqref{eq:Blower-sharp} of Theorem \ref{thm:Blower} when $n$ has at least two distinct prime factors; the inequality $B(n) > (8/\pi^{2}) \, n/\varphi(n)$ of Theorem \ref{thm:Blinear}; the inequality \eqref{eq:Bupper} of Lemma \ref{lem:Bupper}; the identity and the two inequalities of Theorem \ref{thm:rad}; the inequalities \eqref{eq:BT} of Lemma \ref{lem:delta}; and the inequalities \eqref{sh:eq:gapC} and \eqref{sh:eq:gapB} of Proposition \ref{sh:prop:gapC}.

\subsection*{Experiment L: the functions $\sigma^{\pm}$, $\psi^{+}$, $\varphi^{+}$ and the series for $I^{\pm}$}

At $40$ decimal digits, $\rho = 1.1729423808173193221\ldots$ and $\theta = 1.2957309578805061367\ldots$, in agreement with \eqref{eq:rho-theta}; the partial products of $1 + 1/\bigl(p(p+1)\bigr)$ and of $1 + 1/\bigl(p(p-1)\bigr)$ over the odd primes below $10^{6}$ lie below $\rho$ and $\theta$ and within $10^{-6}$ of them. The identity \eqref{eq:SA-minus} and the four product formulas \eqref{eq:SA-ratios} were verified in exact arithmetic for every $n$ with $2 \leq n \leq 3000$. The inequalities \eqref{eq:SA-a} hold for each of the $336$ odd integers $n \leq 2 \cdot 10^{5}$ with $n > 1$ all of whose exponents are at least $2$, and the inequalities \eqref{eq:SA-b} hold for each of the $25968$ odd integers $n \leq 2 \cdot 10^{5}$ having exactly one exponent equal to $1$, at a prime $q \geq 5$, and all other exponents at least $2$. The three series identities of Proposition \ref{sh:prop:series} were verified to $30$ decimal digits for every $n$ with $2 \leq n < 400$ and for $n = 945, 2205, 3465, 45045$.

\section*{Acknowledgments}

The author would like to thank Royce for their valuable support.

\bibliographystyle{plainurl}
\bibliography{biblio}

@article{Lag02,
  title={An {E}lementary {P}roblem {E}quivalent to the {R}iemann {H}ypothesis},
  author={Lagarias, Jeffrey Clark},
  journal={The American Mathematical Monthly},
  volume={109},
  number={6},
  pages={534--543},
  year={2002},
  publisher={Taylor \& Francis},
  doi = {10.1080/00029890.2002.11919883},
}

@article{Her18,
  title={Robin's {I}nequality for {N}ew {F}amilies of {I}ntegers},
  author={Hertlein, Alexander},
  journal={Integers},
  volume={18},
  year={2018}
}

@book{Dick19,
  title={History of the {T}heory of {N}umbers},
  author={Dickson, Leonard Eugene},
  number={256},
  year={1919},
  publisher={Carnegie Institution of Washington},
  address={Washington, D.C, United States}
}

@article{Och12,
  title={Odd perfect numbers are greater than $10^{1500}$},
  author={Ochem, Pascal and Rao, Micha{\"e}l},
  journal={Mathematics of Computation},
  volume={81},
  number={279},
  pages={1869--1877},
  year={2012},
  doi={10.1090/S0025-5718-2012-02563-4}
}

@article{Nil15,
  title={Odd perfect numbers, {D}iophantine equations, and upper bounds},
  author={Nielsen, Pace},
  journal={Mathematics of Computation},
  volume={84},
  number={295},
  pages={2549--2567},
  year={2015},
  doi={10.1090/S0025-5718-2015-02941-X}
}

@article{hagis1982some,
  title={Some results concerning quasiperfect numbers},
  author={Hagis Jr, Peter and Cohen, Graeme L},
  journal={Journal of the Australian Mathematical Society},
  volume={33},
  number={2},
  pages={275--286},
  year={1982},
  publisher={Cambridge University Press},
  doi={10.1017/S1446788700018401}
}

@article{dimitrov2024inequalities,
  title={Inequalities involving arithmetic functions},
  author={Dimitrov, Stoyan},
  journal={Lithuanian Mathematical Journal},
  volume={64},
  number={4},
  pages={421--452},
  year={2024},
  publisher={Springer},
  doi={10.1007/s10986-024-09655-x}
}

@article{Cohen78,
  title={On odd perfect numbers},
  author={Cohen, Graeme L.},
  journal={The Fibonacci Quarterly},
  volume={16},
  number={6},
  pages={523--527},
  year={1978},
  doi={10.1080/00150517.1978.12430302}
}

@article{Zelinsky25,
  title={The Sum of the Reciprocals of the Prime Divisors of an Odd Perfect or Odd Primitive Non-Deficient Number},
  author={Zelinsky, Joshua},
  journal={Integers},
  volume={25},
  pages={\#A59},
  year={2025},
  doi={10.5281/zenodo.15756036}
}

@book{Apostol76,
  title={Introduction to Analytic Number Theory},
  author={Apostol, Tom M.},
  year={1976},
  publisher={Springer-Verlag},
  address={New York, United States},
  series={Undergraduate Texts in Mathematics},
  doi={10.1007/978-1-4757-5579-4}
}

@article{RS62,
  title={Approximate formulas for some functions of prime numbers},
  author={Rosser, J. Barkley and Schoenfeld, Lowell},
  journal={Illinois Journal of Mathematics},
  volume={6},
  number={1},
  pages={64--94},
  year={1962},
  doi={10.1215/ijm/1255631807}
}

@article{Norton60,
  title={Remarks on the number of factors of an odd perfect number},
  author={Norton, Karl K.},
  journal={Acta Arithmetica},
  volume={6},
  number={4},
  pages={365--374},
  year={1960},
  doi={10.4064/aa-6-4-365-374}
}

@article{nielsen2007,
  author  = {Nielsen, Pace P.},
  title   = {Odd perfect numbers have at least nine distinct prime factors},
  journal = {Mathematics of Computation},
  volume  = {76},
  number  = {260},
  pages   = {2109--2126},
  year    = {2007},
  doi     = {10.1090/S0025-5718-07-01990-4}
}

@article{ochemrao2014,
  author  = {Ochem, Pascal and Rao, Micha{\"e}l},
  title   = {On the number of prime factors of an odd perfect number},
  journal = {Mathematics of Computation},
  volume  = {83},
  number  = {289},
  pages   = {2435--2439},
  year    = {2014},
  doi     = {10.1090/S0025-5718-2013-02776-7}
}

@article{laatsch1986,
  author  = {Laatsch, Richard},
  title   = {Measuring the abundancy of integers},
  journal = {Mathematics Magazine},
  volume  = {59},
  number  = {2},
  pages   = {84--92},
  year    = {1986},
  doi     = {10.1080/0025570X.1986.11977227}
}

@article{weiner2000,
  author  = {Weiner, Paul A.},
  title   = {The abundancy ratio, a measure of perfection},
  journal = {Mathematics Magazine},
  volume  = {73},
  number  = {4},
  pages   = {307--310},
  year    = {2000},
  doi     = {10.1080/0025570X.2000.11996860}
}

@article{ryan2003,
  author  = {Ryan, Richard F.},
  title   = {A simpler dense proof regarding the abundancy index},
  journal = {Mathematics Magazine},
  volume  = {76},
  number  = {4},
  pages   = {299--301},
  year    = {2003},
  doi     = {10.1080/0025570X.2003.11953199}
}

@article{holdenerstanton2007,
  author  = {Stanton, William G. and Holdener, Judy A.},
  title   = {Abundancy ``outlaws'' of the form $\frac{\sigma(N)+t}{N}$},
  journal = {Journal of Integer Sequences},
  volume  = {10},
  number  = {9},
  pages   = {Article 07.9.6},
  year    = {2007},
  url     = {https://cs.uwaterloo.ca/journals/JIS/VOL10/Holdener/holdener44.html}
}

@article{holdener2006,
  author  = {Holdener, Judy A.},
  title   = {Conditions equivalent to the existence of odd perfect numbers},
  journal = {Mathematics Magazine},
  volume  = {79},
  number  = {5},
  pages   = {389--391},
  year    = {2006},
  doi     = {10.1080/0025570X.2006.11953437}
}

@article{dris2012,
  author  = {Dris, Jose Arnaldo B.},
  title   = {The abundancy index of divisors of odd perfect numbers},
  journal = {Journal of Integer Sequences},
  volume  = {15},
  number  = {4},
  pages   = {Article 12.4.4},
  year    = {2012},
  url     = {https://cs.uwaterloo.ca/journals/JIS/VOL15/Dris/dris8.html}
}

@article{chenchen2014,
  author  = {Chen, Feng-Juan and Chen, Yong-Gao},
  title   = {On the index of an odd perfect number},
  journal = {Colloquium Mathematicum},
  volume  = {136},
  number  = {1},
  pages   = {41--49},
  year    = {2014},
  doi     = {10.4064/cm136-1-4}
}

@book{hardywright2008,
  author    = {Hardy, G. H. and Wright, E. M.},
  title     = {An Introduction to the Theory of Numbers},
  edition   = {6},
  publisher = {Oxford University Press},
  address   = {Oxford},
  year      = {2008},
  isbn      = {978-0-19-921986-5}
}

@article{sympy2017,
  author  = {Meurer, Aaron and Smith, Christopher P. and Paprocki, Mateusz and {\v{C}}ert{\'i}k, Ond{\v{r}}ej and Kirpichev, Sergey B. and Rocklin, Matthew and Kumar, A. T. and Ivanov, Sergiu and Moore, Jason K. and Singh, Sartaj and Rathnayake, Thilina and Vig, Sean and Granger, Brian E. and Muller, Richard P. and Bonazzi, Francesco and Gupta, Harsh and Vats, Shivam and Johansson, Fredrik and Pedregosa, Fabian and Curry, Matthew J. and Terrel, Andy R. and Rou{\v{c}}ka, {\v{S}}t{\v{e}}p{\'a}n and Saboo, Ashutosh and Fernando, Isuru and Kulal, Sumith and Cimrman, Robert and Scopatz, Anthony},
  title   = {{SymPy}: symbolic computing in {P}ython},
  journal = {PeerJ Computer Science},
  volume  = {3},
  pages   = {e103},
  year    = {2017},
  doi     = {10.7717/peerj-cs.103}
}

@article{numpy2020,
  author  = {Harris, Charles R. and Millman, K. Jarrod and van der Walt, St{\'e}fan J. and Gommers, Ralf and Virtanen, Pauli and Cournapeau, David and Wieser, Eric and Taylor, Julian and Berg, Sebastian and Smith, Nathaniel J. and Kern, Robert and Picus, Matti and Hoyer, Stephan and van Kerkwijk, Marten H. and Brett, Matthew and Haldane, Allan and del R{\'i}o, Jaime Fern{\'a}ndez and Wiebe, Mark and Peterson, Pearu and G{\'e}rard-Marchant, Pierre and Sheppard, Kevin and Reddy, Tyler and Weckesser, Warren and Abbasi, Hameer and Gohlke, Christoph and Oliphant, Travis E.},
  title   = {Array programming with {NumPy}},
  journal = {Nature},
  volume  = {585},
  number  = {7825},
  pages   = {357--362},
  year    = {2020},
  doi     = {10.1038/s41586-020-2649-2}
}

@misc{mpmath2023,
  author       = {Johansson, Fredrik and others},
  title        = {mpmath: a {P}ython library for arbitrary-precision floating-point arithmetic (version 1.3.0)},
  year         = {2023},
  howpublished = {\url{https://mpmath.org/}}
}

@article{Kuhnel50,
  title={Versch{\"a}rfung der notwendigen {B}edingungen f{\"u}r die {E}xistenz von ungeraden vollkommenen {Z}ahlen},
  author={K{\"u}hnel, Ullrich},
  journal={Mathematische Zeitschrift},
  volume={52},
  pages={202--211},
  year={1950}
}

@article{SandorAtanassov24,
  title={Some new arithmetic functions},
  author={S{\'a}ndor, J{\'o}zsef and Atanassov, Krassimir T.},
  journal={Notes on Number Theory and Discrete Mathematics},
  volume={30},
  number={4},
  pages={851--856},
  year={2024}
}

@article{Mandal25,
  title={A note on newly introduced arithmetic functions $\varphi^{+}$ and $\sigma^{+}$},
  author={Mandal, Sagar},
  journal={Notes on Number Theory and Discrete Mathematics},
  volume={31},
  number={2},
  pages={404--409},
  year={2025},
  doi={10.7546/nntdm.2025.31.2.404-409}
}

@article{LucaPomerance10,
  title={On the radical of a perfect number},
  author={Luca, Florian and Pomerance, Carl},
  journal={New York Journal of Mathematics},
  volume={16},
  pages={23--30},
  year={2010},
  url={http://nyjm.albany.edu/j/2010/16-3.html}
}

@article{Grun52,
  title={{\"U}ber ungerade vollkommene {Z}ahlen},
  author={Gr{\"u}n, Otto},
  journal={Mathematische Zeitschrift},
  volume={55},
  pages={353--354},
  year={1952},
  url={http://eudml.org/doc/169261}
}

\end{document}